\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,textwidth=443pt,textheight=658pt,centering,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A Kneser--Tits counterexample of index E\string_\string{7,1\string}\string^\string{66\string} in characteristic zero},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Whitehead groups and half-spin groups}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\ph}{\varphi}
\newcommand{\ep}{\varepsilon}
\newcommand{\OO}{\mathrm O}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GO}{\mathrm{GO}}
\newcommand{\PGO}{\mathrm{PGO}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SK}{\operatorname{SK}_1}
\newcommand{\sn}{\operatorname{sn}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cdtwo}{\operatorname{cd}_2}
\newcommand{\one}{\mathbf 1}
\newcommand{\eref}[1]{\eqref{eq:#1}}
\newcommand{\sref}[1]{\S\ref{sec:#1}}
\newcommand{\lref}[1]{Lemma~\ref{lem:#1}}
\newcommand{\pref}[1]{Proposition~\ref{prop:#1}}
\newcommand{\lead}[1]{\par\medskip\noindent\textit{#1.}\enspace\ignorespaces}
\title{\LARGE A Kneser--Tits counterexample of index \(E_{7,1}^{66}\)\\[3pt]
in characteristic zero}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026; expanded December 31, 2026}

\begin{document}
\maketitle
\begin{abstract}
By comparing residue signs at zero and infinity we exhibit a simply
connected group $G$ of index $E_{7,1}^{66}$ over $\C(a,b,c,d,t)$
with split Tits algebras and Whitehead group of order two. Extension
to $k(t)$, where $k=\C((a))((b))((c))((d))$, and completion at
either place induce isomorphisms on Whitehead groups.

The derived Levi is $\Spin(\ph\perp(-t)\ph)$ for
$\ph=\langle a,b,ab,c,d,cd\rangle$. The normalized Clifford volume
of the first summand generates the quotient. A proper similitude
can lift to the Levi at zero and infinity with opposite residue
signs. A lift over $k(t)$ forces these signs to agree. To compare
them we deform a maximal isotropic graph together with the prime
determined by the multiplier of its defining map.

Let $X$ be a smooth projective geometrically integral curve over
$k_2=\C((a))((b))$ and replace $t$ by a nonconstant $f\in k_2(X)$.
Among the completions of $k(X)$ at closed points of $X_k$, the
nontrivial Whitehead groups occur precisely above odd-degree points
of $X$ where $f$ has odd order. Each has order two with the same
Clifford generator. In the product topology the closure of $G(k(X))$
consists of the tuples whose classes agree at these points. For $n>0$
such points the index is $2^{n-1}$, unbounded even on the projective line.
\end{abstract}

\section{Introduction}\label{sec:intro}

For a simply connected, absolutely almost simple isotropic group $G$
over $F$, let $G(F)^+$ be generated by the $F$-points of the unipotent
radicals of proper $F$-parabolics. The Kneser--Tits problem asks
whether $W(G,F)=G(F)/G(F)^+$ is trivial.

Our nontrivial class over $\C(a,b,c,d,t)$ is represented by a spin lift of
$h_*=\diag(-I_6,I_6)$ for $q(x,y)=\ph(x)-t\ph(y)$, where
$\ph=\langle d_1,\ldots,d_6\rangle=\langle a,b,ab,c,d,cd\rangle$.
Since $\det\ph=(abcd)^2$, $h_*$ and $1$ have the same multiplier
and spinor norm. We distinguish them by multiplying the diagonal
signs in each pair $x_i,y_i$.

On the $(x_i,y_j)$-plane put $z=td_j/d_i$. Reflecting in $(1,0)$
and then in $(1,1)$ gives spinor norm $1-z$ modulo squares. Both
diagonal entries $(1+z)/(1-z)$ reduce to $1$ at zero and $-1$ at
infinity, reversing two paired signs if $i\ne j$. In
Example~\ref{ex:jump} four such factors reverse all six signs.
Their product lifts at both places but has no global lift.

The matrix $h_*$ itself lifts globally and has negative paired signs
at both places. Suppose its spin lift were elementary at zero.
Weak approximation on the unipotent factors over $k(t)$, followed by
projection from the open cell to the Levi, would give a rational Levi
point whose image approximates $h_*$ at zero and $1$ at infinity.
By local constancy its paired signs would then be opposite, contrary
to Theorem~\ref{thm:two}.

\subsection{The centre of the anisotropic kernel}
Platonov's examples in type $A$ give a negative answer to the general
problem \cite[\S\S1--2]{Gi}. For $E_{7,1}^{66}$ and $E_{8,2}^{66}$
the derived anisotropic kernels both have type $D_6$. For the latter
index Parimala, Tignol and Weiss proved generation over every field
\cite[Theorem~1.2]{PTW}. The argument of Skip Garibaldi recorded
in \cite[\S4]{PTW} also gives $R$-triviality for adjoint $E_7$ in
characteristic zero with trivial Tits algebras and vertex $1$ circled.

To see where simple connectivity enters, let $S$ be a maximal split
torus, $L=Z_G(S)$ and $H=[L,L]$. In the rank-two calculation for $E_8$,
$S\cap H=Z(H)$, so $L/S$ is adjoint. In our rank-one
group the intersection is generated by just one involution $\eta$.
The two quotients occur in the sequence of central isogenies
\[
 H=\Spin(q)\ \longrightarrow\
 L/S=H/\langle\eta\rangle\ \longrightarrow\
 H/Z(H)=\PGO^+(q).
\]
Our form is anisotropic and lies in the third power $I^3$ of the
fundamental ideal. In characteristic zero the similarity factors of
such a twelve-dimensional form are generated by squares and norms from
quadratic extensions hyperbolizing it. The group on the right is
therefore $R$-trivial \cite[Theorem~1.1(ii) and Corollary~2.19]{PTW}.
The middle group is the half-spin quotient in which a lift of $h_*$
survives modulo $R$. The involution $\eta$ acts as $-I_{12}$ on the
vector space, reversing both signs in every pair and preserving their
product.

\subsection{The Whitehead group}
Our example is defined over the rational function field $K'=k'(t)$
with $k'=\C(a,b,c,d)$. To detect its classes we extend constants to
$k=\C((a))((b))((c))((d))$ and use the two completions
$K_0=k((t))$ and $K_\infty=k((t^{-1}))$ of $K=k(t)$. We denote the
coordinate vectors of $q$ by $e_1,\ldots,e_{12}$ and use the Clifford
convention $e_i^2=q(e_i)$.

\begin{mainthm}\label{thm:main}
There is a simply connected, absolutely almost simple group $G$ over
$K'$ of index $E_{7,1}^{66}$ with split Tits algebras and a minimal
parabolic with derived Levi $H=\Spin(q)$. The index is unchanged over
$K,K_0,K_\infty$. For $v=0,\infty$ extension of scalars gives
isomorphisms
\[
       W(G,K')\ \xrightarrow{\ \sim\ }\ W(G,K)
              \ \xrightarrow{\ \sim\ }\ W(G,K_v)\ \simeq\ \Z/2 .
\]
The image of
\begin{equation}\label{eq:witness}
          u_*=(abcd)^{-1}e_1 e_2 e_3 e_4 e_5 e_6\in H(K')
\end{equation}
generates each quotient.
\end{mainthm}

The biquaternion comparison in our subsequent paper \cite[Theorem~C]{PW2}
and the calculation of Hazrat and Wadsworth
\cite[Corollary~3.6(ii) and Theorem~5.7]{HW} also give the order of
$W(G,K')$ independently of the two-place identity and residue calculation below.

The vector image of $u_*$ is $h_*$. The biquaternion calculation
already gives the order of $\Spin(\ph)(k')/R$. The difficulty is
to show that $u_*$ survives both inclusion into $\Spin(q)$ and passage
to $L/S$. Chernousov and Merkurjev
\cite[Theorem~6.7 and Example~6.9]{CMS} study $\Spin/R$ under the
addition of independent generic one-dimensional summands. Here a
single parameter ties the last six coefficients to the first six,
and rational curves in the whole Levi must be taken into account.

On $\mathbb P^1_k$ only zero and infinity have nontrivial local
Whitehead groups. Equality of the two classes characterizes the
closure of $G(K)$ in the product. For curves and functions over $\C((a))((b))$,
Theorem~\ref{thm:curve} gives a diagonal image on a set of places
that can have any even cardinality.

Gille studied specialization of weak approximation for anisotropic
simply connected groups of type $E_7$ \cite[Proposition~5.2.1 and Example~5.2.2]{G15}.
Here $G$ is isotropic and we compute the full defect for the closed
points of the curve. On the projective line the set of places also
detects nonvanishing of the global quotient
(Corollary~\ref{cor:linecriterion}). For monomial substitutions
the test is independence of the five exponent vectors modulo two
(Corollary~\ref{cor:monomial}).

\subsection{Why the signs agree}
At each of $0,\infty$ a normalized proper similitude gives two
residue similitudes of $\ph$ with common multiplier. Their ratio is
an isometry whose diagonal residues give the six paired signs of
the opening example. A local lift to $L$ forces these signs to be
all positive or all negative. Theorem~\ref{thm:two} says that for a
point of $L(K)$ the choice agrees at zero and infinity. Local
constancy then gives the obstruction to approximation described
above (Corollary~\ref{cor:nonzero}).

The factor $1-z$ in the spinor norm has a simple zero at the pole of
the plane matrix. At a finite pole of an isometry, rescaling and
reducing a vector of maximal pole order gives an isotropic line.
Modifying the lattice along this line shortens a quotient of lattices.
Its contribution to the sign comparison depends only on the prime.
If the spinor norm is trivial, each prime occurs evenly and the
contributions cancel.

At $t=0$ we adjust the valuation of the multiplier by powers of a
liftable block exchange $P$ with multiplier $-t$. At a finite prime
$p\ne t$ an odd valuation calls for a maximal isotropic subspace.
We realize it as a graph and deform its defining map to a scalar
multiple of an isometry. At this endpoint the multiplier must be
a square, whereas a fixed prime would prescribe the original
multiplier, possibly a nonsquare. We therefore vary the
prime with the multiplier, keeping its degree fixed to control the
reduction at infinity.

The resulting paths reduce every class to the first block. Over $k$
the signs count its spin classes. Over $k'$ a residue calculation
confines the image of Rost's injection in fourth cohomology to the
line spanned by $(a)\cup(b)\cup(c)\cup(d)$.

To compare several zeros and poles on a curve we interchange reduction
at a point with reduction in the coefficient field. A pole on a third
divisor through the intersection can obstruct this interchange.
The line modifications remove such poles, and the two-place identity
accounts for their signs. Two interchanges isolate the pair labelled
$cd$. The determinant on this plane recovers the class of a global
point in every nontrivial local quotient.

\subsection{The range of the example}
Our companion preprint \cite[Theorems A, C and E]{PW} gives
counterexamples for $E_{8,1}^{91}$ and $E_{8,1}^{133}$ and proves
vanishing for $E_{7,1}^{66}$ when $\operatorname{char}F\ne2$ and
$\cdtwo F\le3$. The fields here lie outside that range and outside
the bound $\dim^{\mathrm{sep}}_2 F\le 2$ in \v{C}esnavi\v{c}ius's
vanishing theorem for this index \cite[Theorem~7.1(iii)]{Ce}.
The symbol $(a)\cup(b)\cup(c)\cup(d)\cup(t)$ in mod-two cohomology
remains nonzero over $K_0$, as its successive residues at $t,d,c,b,a$
give $1\in H^0(\C,\Z/2)$. At infinity $t^{-1}$ represents the class
of $t$ and gives the identical calculation. Theorem~\ref{thm:main}
is independent of these vanishing results. Appendix~\ref{sec:other}
compares five other exceptional indices.

\section{Residue signs in dimension six}\label{sec:signs}

The six coefficients of $\ph$ are the nonzero elements of two
planes of square classes, one spanned by $a,b$ and the other by
$c,d$. The composite Laurent valuation $v$ of $k$ takes the
$d$-valuation first, then $c,b,a$, with value group $\Z^4$ and
final residue field $\C$. Taking square roots of principal units
at each step and listing the parity coordinates in the order
$a,b,c,d$ gives
\[
 k^\times/k^{\times2}\simeq\F_2^4,\qquad
 (v(d_i)\bmod 2)_{i=1}^6=(1000,0100,1100,0010,0001,0011),
\]
where $d_i=\ph(e_i)$. Thus the two planes are complementary.
We denote the set of six displayed vectors by $\mathcal D$.

For $x\ne0$ all finite terms $v(d_i)+2v(x_i)$ are distinct, so their
minimum is $v(\ph(x))$. Thus $\ph$ is anisotropic and its nonzero
values represent precisely $\mathcal D$. A similarity factor must
translate $\mathcal D$ to itself. Translation by a member introduces
zero. For a vector with both plane components nonzero, adding a
nonzero vector of the first plane different from its first component
still gives two nonzero components. The translation stabilizer is
therefore trivial. In particular every similarity factor of $\ph$
over $k$ is a square.

\subsection{Signs and reflections}
For $A\in\OO(\ph)(k)$ the minimum in column $i$ occurs in row $i$.
In particular $A_{ii}$ is a unit of residue $\pm1$, and
\[
        2v(A_{ji})+v(d_j)>v(d_i)\qquad(j\ne i).
\]
Applying this inequality twice shows that the off-diagonal terms in
the diagonal of a product have positive valuation. Hence
\[
       \ep:\OO(\ph)(k)\longrightarrow\{\pm1\}^6,\qquad
       A\longmapsto(\overline{A_{ii}})_i
\]
is a homomorphism. We denote the all-positive vector by $\one$.
For a pair of similitudes with common multiplier we use the relative sign
\[
                         e(A,D)=\ep(A^{-1}D).
\]
After division by a common square root of the multiplier, the $i$-th
entry of $e$ is the product of the two signs with label $i$. Changing
the root negates both signs. Thus $e$ is a homomorphism on such pairs,
unchanged by exchange of the two entries or by simultaneous scalar
multiplication.

For a reflection $r_x$ the spinor norm is $\sn(r_x)=[\ph(x)]$,
where brackets denote square classes. Its $j$-th diagonal entry is
$1-2d_jx_j^2/\ph(x)$, so its unique negative sign marks the minimizing
index. Thus each reflection contributes one sign, and the position of
that sign determines its spinor norm. Encoding a negative sign by
$m_i=1$ and a positive sign by $m_i=0$, we obtain by
Cartan--Dieudonn\'e the determinant and spinor norm of any isometry
in additive notation
\begin{equation}\label{eq:parity}
  \left(\sum_i m_i,\ m_1+m_3,\ m_2+m_3,\ m_4+m_6,\ m_5+m_6\right).
\end{equation}
In the kernel the last four coordinates force $m_1=m_2=m_3$ and
$m_4=m_5=m_6$. Since each triple has odd length, the determinant
condition makes the two values equal. This leaves just $\one$ and
$-\one$, the signs of $I_6$ and $-I_6$.

\subsection{Constancy along curves}

Two points are directly $R$-equivalent if a rational map from the
affine line defined at $0,1$ joins them. This generates $R$-equivalence.
In a group, translation and multiplication of paths combine any such
chain into one path. We denote the subgroup of points equivalent to
$1$ by $RX(F)$ for a group $X$ over $F$.

To see why the sign cannot change along a spin path, we use
the description of $\ph$ as an Albert form. For an extension $F/k'$
let $B_F=(a,b)_F\otimes_F(c,d)_F$ in quaternion notation, and
let $B=B_k$. The exceptional isomorphism $D_3=A_3$ gives
\begin{equation}\label{eq:albert}
      \Spin(\ph)\simeq\SL_1(B),\qquad
      \PGO^+(\ph)\simeq\PGL_1(B).
\end{equation}
Since $-1$ is a square, $\ph$ represents the difference of the two
quaternion norms in the Witt ring. The even Clifford components have
degree four and Brauer class $[B]$. The half-spin representation
gives the first isomorphism and passage to adjoint groups the second
\cite[\S\S15--16, 26]{KMRT}. Both are defined already over $k'$
with $B_{k'}$ in place of $B$.

The algebra $B$ is division. Giving the four quaternion generators
half the values of their squares assigns the sixteen standard
monomials distinct values modulo $\Z^4$. In a product of two nonzero
elements the leading monomials therefore give the unique term of least
value. This also proves that $B_{k'}$ is division.

An orthogonal path of constant spinor norm gives a spin path
after division by its initial value. This observation allows us to
compare all six signs, even when the initial value does not lift.

\begin{lemma}\label{lem:constant}
Let $C(z)\in\OO(\ph)(k(z))$ be regular at $z=0,1$. If its spinor
norm comes from $k^\times/k^{\times2}$, then
$\ep(C(0))=\ep(C(1))$.
\end{lemma}

\begin{proof}
The determinant of $C$ is constant, so multiplication by a fixed
reflection if necessary makes $C$ proper without changing the
assertion. On $\SO(\ph)$ the spinor norm is the boundary of the
spin cover. At either endpoint the corresponding $\mu_2$-torsor
over the local ring is given by a unit modulo squares, since the
ring is local and $2$ is invertible. Unit classes inject into the
square classes of the fraction field of this discrete valuation ring.
The specialized spinor norm is therefore the prescribed constant
class. It follows that $C(z)C(0)^{-1}$ lifts to $\Spin(\ph)(k(z))$,
and the lift extends at both ends by finiteness of the cover and
normality of the local rings.

Under \eref{albert}, Voskresenski\u{\i}'s theorem
\cite[Theorem~7.1]{Gi} identifies $\Spin(\ph)(k)/R$ with $\SK(B)$.
The quotient of the endpoints of the lifted path is consequently
a product of commutators in $B^\times$. To see why $\ep$ kills
their vector images, consider one commutator. The projective
classes of its two entries lift to $\GO^+(\ph)(k)$ by Hilbert 90.
Since the multipliers are squares, both lifts can be scaled to
isometries. Over an algebraic closure we can also scale the entries
in $B^\times$ to reduced norm one. Their vector images then agree
with the chosen isometries up to central signs. All scalars cancel
in the commutator, so its vector image is a commutator in
$\SO(\ph)(k)$ and has trivial sign.
\end{proof}

We also need rational curves in each component of $\GO(\ph)$ over
any extension $F/k'$. By \eref{albert} the projective proper group
over $F$ is open in $\mathbb P(B_F)$. The scalar $\Gm$-torsor over
it is generically trivial, so $\GO^+(\ph)$ is rational. A reflection
translates it to the other component. In a connected rational group
over an infinite field, a single translate of a rational chart contains
any two given rational points. The two open conditions on the translating
element have nonempty intersection, which contains a rational point by density.
A line in the chart gives the required path.

\section{The rank-one Levi and its double cover}\label{sec:cover}

The construction of $G$ uses two properties of $q$. First, the
summands have values of opposite $t$-adic parity at zero. At infinity
scaling by $-1/t$ and reversing the blocks gives the identical test.
Thus $q$ is anisotropic over both completions and over
$K,K'$. Second, the signed discriminant of $\ph$ is trivial. Hence
$q=\langle1,-t\rangle\otimes\ph$ lies in $I^3$ already over $K'$,
where $I$ is the fundamental ideal in the Witt ring. In particular
the Clifford invariant vanishes.

The latter property allows us to twist the split simply connected
group of type $E_7$ together with its standard parabolic at vertex $1$.
In Bourbaki numbering the horizontal chain is $1,3,4,5,6,7$ with $2$
attached to $4$. The derived Levi is the split spin group in dimension
twelve. The oriented form $q$ defines a cocycle in the split special
orthogonal group whose obstruction to lifting is precisely the Clifford
invariant \cite{KMRT}.

The lift can be written down over a field of degree $64$. Let
$q_0=12\langle1\rangle$ have orthonormal basis $v_1,\ldots,v_{12}$,
let $\iota^2=-1$ in $\C$, and set
\[
   \Omega=K'(\sqrt a,\sqrt b,\sqrt c,\sqrt d,w),\qquad w^4=t .
\]
The coordinate valuations give
$\operatorname{Gal}(\Omega/K')\simeq(\Z/2)^4\times\Z/4$.
An isometry $q\to q_0$ over $\Omega$ has diagonal $(s,\iota w^2s)$
with $s=(\sqrt a,\sqrt b,\sqrt a\sqrt b,\sqrt c,\sqrt d,\sqrt c\sqrt d)$.
For the four sign changes of the square roots and for $w\mapsto\iota w$,
the orthogonal cocycle reverses the signs on the respective sets
\[
 \{1,3,7,9\},\quad \{2,3,8,9\},\quad
 \{4,6,10,12\},\quad \{5,6,11,12\},\quad \{7,8,9,10,11,12\}.
\]
Let $C_1,\ldots,C_5$ be the corresponding Clifford products of the
$v_i$ in increasing order. These norm-one products lift the indicated
sign changes. They commute since the sets have even size and pairwise
even intersections. The first four square to $1$, but $C_5^2=(-1)^{15}=-1$.

This last sign explains the fourth root of $t$. For
$\sigma=(m_1,\ldots,m_4,r)$ let $\epsilon_\sigma\in\{0,1\}$ be the
parity of $r$. The lifts $b_\sigma=C_1^{m_1}\cdots C_4^{m_4}C_5^{\epsilon_\sigma}$
depend only on the action on the five square roots. Their obstruction
$2$-cocycle is
\[
        b_\sigma\,\sigma(b_\tau)\,b_{\sigma\tau}^{-1}
                  =(-1)^{\epsilon_\sigma\epsilon_\tau}.
\]
Replacing $C_5^{\epsilon_\sigma}$ by $C_5^r$ removes this factor
since the products are defined over $K'$ and $C_5$ has order four.
We thus obtain a $1$-cocycle in $\Spin(q_0)$ lifting the orthogonal
cocycle.

Twisting the parabolic pair by this cocycle gives a group $G$ with
split Tits algebras, since the cocycle takes values in the simply
connected group. Now $H=\Spin(q)$ is anisotropic and the
complementary central torus is split of dimension one. The parabolic
is therefore minimal and the index is $E_{7,1}^{66}$
\cite[Theorems~2 and 3]{PS}, also after the extensions in
Theorem~\ref{thm:main}. To recover the Levi itself we still need the
intersection of $H$ with that torus.

\subsection{The central involution}
In the simple coroot basis the highest coroot
$\zeta=(2,2,3,4,3,2,1)$ pairs with the simple roots as
$(1,0,0,0,0,0,0)$. It is primitive, so its image is the connected
central torus $S$ of $L$. The character group of $L/H$ is generated
by $\omega_1$, of degree two on $S$. Thus $S\cap H$ is generated by
$\zeta(-1)$. The weights $\omega_2,\omega_3,\omega_7$ restrict to the
two fork weights and the vector weight of $D_6$. Their values on
$\zeta(-1)$ are $+1,-1,-1$, respectively. In particular the vector
image of the involution is $-I_{12}$.

The diagonal action on the two summands of $q$ distinguishes the two
central involutions above $-I_{12}$. For the vector representation
$\pi:H\to\SO(q)$ this action has a lift
\[
      j:\SO(\ph)\longrightarrow H,\qquad
      \pi j(A)=\diag(A,A).
\]
To construct it we multiply the commuting images of $\Spin(\ph)$ in
the spin groups of the two summands. Rescaling the second form
preserves the spin cover, as one sees after adjoining a square root
of the scale. The two choices of root differ by the central isometry
$-I$, which acts trivially by conjugation on the spin group.
The two images of $-1$ in $H$ multiply to $1$, giving descent to
$\SO(\ph)$. Thus $\eta=j(-I_6)$ is a central involution above
$-I_{12}$. Conjugation by a reflection exchanges the two such
involutions by negating the Clifford volume element. We may therefore
identify $\zeta(-1)$ with $\eta$ and obtain
\begin{equation}\label{eq:levi}
     L=(H\times\Gm)/\langle(\eta,-1)\rangle,\qquad
     \rho:L\longrightarrow\GO^+(q),\quad [h,r]\longmapsto r\pi(h).
\end{equation}
This choice can be made over $K'$.

\subsection{The lifting condition}
In dimension $2m$ a similitude of multiplier $\lambda$ is proper
if $\det=\lambda^m$. The cover $\rho$ in \eref{levi} has kernel
generated by $[-1,1]$ and is geometrically surjective. We will
also need the double cover $H\to\overline H=H/\langle\eta\rangle=L/S$.
Over any extension $F/K'$ the two covers give the respective boundary
maps
\[
\begin{aligned}
 \theta &: \GO^+(q)(F)\longrightarrow F^\times/F^{\times2},
     & \theta|_{\SO(q)(F)}&=\sn_q,\\
 \partial &: \overline H(F)\longrightarrow F^\times/F^{\times2},
     & \partial(\bar\ell)&=[\lambda(\rho(\ell))].
\end{aligned}
\]
The restriction of $\theta$ is the spinor norm because
$\rho^{-1}(\SO(q))=H$. For the second formula, every $\bar\ell$
lifts to $\ell\in L(F)$ since $S$ is split. Writing $\ell=[h,r]$
over a separable closure gives
$r^2=\lambda(\rho(\ell))$. A Galois element changes $h$ by $\eta$
precisely when it changes the sign of $r$.

We call a proper similitude $g$ \emph{liftable} if it lifts to $L$,
that is, if $\theta(g)=1$. Scalars lift, as does $\diag(M,M)$ for
$M\in\GO^+(\ph)(F)$. For $r^2=\lambda(M)$ the point $[j(M/r),r]$
is independent of the choice of root precisely because $j(-I_6)=\eta$.
The boundary $\partial$ will enter when we seek representatives in
$H$ for classes modulo $R$.

In the polynomial and local calculations below let $\kappa=k'$ or
$k$, and let $F=\kappa$ or $\kappa(z)$. We use residue signs only
for $\kappa=k$. For a monic irreducible $p\ne t$ in $F[t]$,
the cover $\rho$ extends over $F[t]_{(p)}$, since both forms are
unimodular there and $2$ is invertible. The diagonal construction
of $j$ and the quotient by $(\eta,-1)$ work over this ring. Thus
an integral invertible proper similitude has boundary of even
$p$-valuation. Specialization in an auxiliary parameter will use
the unit-class argument of \lref{constant}.

\section{Reduction at zero and infinity}\label{sec:local}

The two places admit common coordinates. At zero $s=t$, while at
infinity $s=t^{-1}$ and we interchange the blocks after multiplying
$q$ by $-1/t$. In both cases the local form over $F((s))$ is
$q_s=\ph\perp-s\ph$. Since $\ph$ remains anisotropic over $\kappa(z)$
by specialization, parity gives, with $\ord_s x$ denoting the least
coordinate valuation,
\[
      \ord_s q_s(x,y)=\min(2\ord_s x,1+2\ord_s y).
\]
Applying this to the columns of a similitude $g$ of unit multiplier
and its inverse gives, in these local coordinates,
\begin{equation}\label{eq:blocks}
       g=\begin{pmatrix} A&sB\\ C&D\end{pmatrix}
           \in\GL_{12}(F[[s]]),\qquad
       r_v(g)=(\bar A,\bar D),\quad v=0,\infty .
\end{equation}
Reduction is a homomorphism to pairs of similitudes of $\ph$ with
common multiplier $\overline{\lambda(g)}$. This follows by comparing
the first block of the form equation modulo $s$ and the second after
division by $s$. For proper $g$ the two orientations agree, by the
determinant.

\begin{lemma}\label{lem:local}
For an isometry $g$ with reductions $(A_0,D_0)$ one has
\begin{equation}\label{eq:spin}
   \sn_{q_s}(g)=\sn_\ph(A_0)\sn_\ph(D_0)[-s]^{\nu(D_0)},
               \qquad \nu(D_0)=(1-\det D_0)/2 .
\end{equation}
For a liftable proper similitude of unit multiplier the two reductions
are proper and
\begin{equation}\label{eq:rel}
                    \sn_\ph(A_0^{-1}D_0)=1 .
\end{equation}
\end{lemma}
\begin{proof}
For constant block isometries \eref{spin} follows by factoring each
block into reflections. The kernel of diagonal reduction contributes
nothing to the spinor norm. For $g$ in this kernel, $g-I$ is strictly
block lower triangular modulo $s$, so $(g-I)^2$ is divisible by $s$.
The binomial series for $g^{1/2}$ therefore converges in the matrix
ring. Taking adjoints for $q_s$ gives the series for $(g^{-1})^{1/2}$,
which is the inverse by the formal power series identity. Thus $g$
is a square of an isometry, proving \eref{spin} after removal of the
constant blocks. For proper isometries rescaling the form leaves
the spinor norm unchanged, so the formula also computes the original
spinor norm at infinity.

To reduce the second assertion to this computation, let $M=A_0$ if
$A_0$ is proper and otherwise compose $A_0$ with a reflection. Left
division by $\diag(M,M)$ and by the square root congruent to $1$ of
$\lambda(g)/\lambda(M)$ leaves the ratio of the reductions unchanged.
Both divisors lift, so the resulting isometry has trivial spinor norm.
Its valuation in \eref{spin} forces the second reduced block to be
proper, hence also the first. The unit part gives \eref{rel}.
\end{proof}

\subsection{Normalizing an odd valuation}
To reach a unit multiplier we need a liftable similitude whose
multiplier has valuation one at zero. The exchange of the two blocks
has the right multiplier, but its lift depends on the orientation.
For a fixed coordinate reflection $R$ of $\ph$ and a diagonal sign
matrix $U$ of size six we use the notation
\[
      J=\begin{pmatrix}0&tI_6\\ I_6&0\end{pmatrix},\qquad
      J_U=J\diag(U,U).
\]
\begin{lemma}\label{lem:torus}
For exactly one $U\in\{I_6,R\}$ the family $x I_{12}+yJ_U$ lifts
over the entire open set $x^2-ty^2\ne0$. For the other choice its
boundary is $[x^2-ty^2]$ over every extension of $K'$.
\end{lemma}
\begin{proof}
For either choice the multiplier is $f=x^2-ty^2$ and the determinant
is $f^6$. The pullback of the double cover is a $\mu_2$-torsor over
$K'[x,y,1/f]$. This ring is factorial and $f$ is irreducible since
$t$ is nonsquare. By the Kummer sequence the torsor is given by a
unit $b f^i$ modulo squares, with $b\in (K')^\times$ and $i=0,1$.
Evaluation at $(1,0)$ removes $b$. At $(0,1)$ the two matrices differ
by $\diag(R,R)$, a product of reflections of spinor norm $[-t]$.
Since this is nonsquare the two exponents differ.
\end{proof}

\lead{The orientation for the chosen cover}
With $\eta=j(-I_6)$ the lifting choice is $U=R$. It suffices to test
$J$ over the quadratic extension given by $r^2=-t$ and to compute the
descent of a lift. For $f_i=e_{i+6}$ the elements
$b_i=e_i f_i/(d_i r)$ commute and have square $-1$. The Clifford product
\[
              \gamma=\prod_{i=1}^6\frac{1-b_i}{\sqrt{2}}
\]
has norm one and sends $e_i,f_i$ by conjugation to $f_i/r,-r e_i$.
Thus $[\gamma,r]$ lies over $J$. Its spin component satisfies
$\gamma^2=\prod_i b_i=-\eta$, since grouping the first six
vectors before the last six takes $15$ transpositions and the two
normalized volume elements multiply to $j(-I_6)$. Conjugating
$r$ to $-r$ therefore takes $[\gamma,r]$ to
$[\gamma^{-1},-r]=[-\gamma,r]$. Hence $J$ does not lift over $K'$.

Henceforth $U=R$ and $P=J_U$, so $\lambda(P)=-t$ and $P^2=tI_{12}$.
The section in \lref{torus} supplies rational paths between lifts up
to the central kernel, since the parameter space is open in the plane.

\subsection{The two sign maps}
Over $k$ we can now compare the signs of the two blocks for an
arbitrary proper similitude. Since $\ord_v(-t)=\pm1$, a unique power
of $P$ removes the valuation of its multiplier. For $v=0,\infty$
and $g\in\GO^+(q)(K_v)$ this gives
\begin{equation}\label{eq:delta}
    j_v=\frac{\ord_v\lambda(g)}{\ord_v(-t)},\qquad
    \delta_v(g)=e\bigl(r_v(P^{-j_v}g)\bigr).
\end{equation}
Conjugation by $P$ exchanges the reduced blocks and conjugates both
by $U$, preserving $e$. Hence $\delta_v$ is a homomorphism, trivial on
$P$ and on scalars since $P^2=tI_{12}$. It is locally constant in the
place topology, as normalization and reduction are fixed in a small
neighborhood. By \eref{rel} and \eref{parity} the only possible values
on liftable elements are $\one$ and $-\one$.

In fact $\delta_v$ is trivial on the entire torus of \lref{torus}
for the lifting choice. If both coefficients of $xI_{12}+yP$ are
nonzero, $2\ord_v x$ and $2\ord_v y+\ord_v t$ have opposite parity.
Division by $xI_{12}$ when the first is smaller, and by $yP$ otherwise,
leaves $I_{12}+uP$ with $u=y/x$ or $x/(ty)$, respectively.
In either case $2\ord_v u+\ord_v t>0$, so the multiplier is a unit
and both diagonal reductions are $I_6$. If one coefficient
vanishes the assertion follows directly from triviality on scalars
and on $P$.

For a rational proper similitude $g$ the discrepancy between the two
places is measured by
\[
                        \Delta(g)=\delta_0(g)\delta_\infty(g).
\]
A constant block isometry of determinant one has $\Delta=\one$, since
the places simply exchange its blocks. The plane calculation from the
introduction gives a proper isometry with $\Delta\ne\one$.

\begin{example}\label{ex:jump}
For $i\ne j$ consider $x=(e_i,e_j)$ and $y=(e_i,0)$ in two copies
of the six-dimensional coordinate space. On the plane of coordinates
$i$ in the first block and $j$ in the second, division of the form
by $d_i$ gives $\langle1,-z\rangle$ with $z=td_j/d_i$. The product
$g_{ij}=r_xr_y$ acts on this plane by
\[
          \frac{1}{1-z}\begin{pmatrix}1+z&2z\\2&1+z\end{pmatrix},
          \qquad \sn_q(g_{ij})=[d_i(d_i-td_j)]=[1-z].
\]
Both diagonal residues are $1$ at zero and $-1$ at infinity. Thus
$\Delta(g_{ij})$ is negative exactly at $i,j$. The simple zero of
$1-z$ prevents a rational lift.

If each factor $g_{ij}$ is drawn as an edge joining $i$ to $j$,
a change of all six signs means that every vertex has odd degree.
With three edges this would require a perfect matching. Each factor
contributes an odd valuation to the spinor norm at infinity, so a
lift there requires an even number of edges. Thus at least four factors of
this kind are needed. The product $g_{12}g_{13}g_{14}g_{56}$ attains
this bound, with vertex degrees $(3,1,1,1,1,1)$ and spinor norm
\[
       \left[\prod_{\lambda\in\{b/a,b,c/a,c\}}(1-\lambda t)\right].
\]
The polynomial has constant term one and leading coefficient
$(bc/a)^2$, so the product lifts at both places with signs $\one$
at zero and $-\one$ at infinity. Its four distinct simple zeros
preclude a global lift.
\end{example}

\section{Interpolation of quadratic lattices}\label{sec:lattice}

To compare signs we must realize a change of lattice at a single
finite prime by a matrix over the rational function field. The
lattice alone leaves the basis undetermined. We prescribe its
reduction at zero and bound the column degrees so that reduction
at infinity makes sense even as the lattice varies.

Let $F=\kappa$ or $\kappa(z)$, $\Lambda=F[t]^{12}$, and let $p\ne t$ be monic
irreducible of degree $n$, with residue field $E=F[t]/(p)$. Denote
by $(\, ,\,)$ the polarization of $q$ divided by two. We use two
lattices $N$ in $F(t)^{12}$, with an associated monic polynomial $m$.

\lead{A line}
An isotropic line $\ell$ in the residue space at $p$ admits a
generator lifted to $v\in\Lambda$ with $p^2\mid q(v)$. The second
congruence can be achieved by adding $p$ times a vector because
$(v,-)$ is nonzero modulo $p$. The corresponding lattice is
\begin{equation}\label{eq:line}
   N_\ell=\{w\in\Lambda:(v,w)\equiv0\bmod p\}+F[t]\,v/p,
                    \qquad m=1 .
\end{equation}
If $v'=bv+pw$ is another such lift with $p\nmid b$, comparing
norms modulo $p^2$ gives $(v,w)\equiv0\bmod p$. Thus the lattice is
independent of the lift, as is seen locally at $p$ and away from $p$.
It is integral, and $N_\ell\cap\Lambda$ has colength one in each
lattice over the local ring at $p$. In particular $N_\ell$ is
self-dual there. We call such a pair of self-dual lattices neighbors.

\lead{A maximal subspace}
A totally isotropic subspace $W\subset E^{12}$ of dimension six gives
\begin{equation}\label{eq:space}
      N_W=\{w\in\Lambda:w\bmod p\in W\},\qquad m=p .
\end{equation}
In both constructions $Q=q/m$ takes polynomial values on $N$ and
the determinant ideal relative to $\Lambda$ is $(m^6)$.

A basis for $N$ reproducing the two blocks of $q$ must have six
columns of $Q$-degree zero and six more of $Q$-degree one. The
freedom in these columns is exactly what is needed to prescribe
the reductions at zero. The degree bound at infinity gives the
dimension count, and anisotropy makes evaluation at zero injective.

\begin{prop}\label{prop:interpolate}
There is a proper similitude $M$ of $\ph$ over $F$ with multiplier
$m(0)$. For any such $M$ there is a unique matrix $g$ such that
\begin{equation}\label{eq:basis}
   g\Lambda=N,\qquad q(gw)=m q(w),\qquad r_0(g)=(M,M).
\end{equation}
It is proper. In the line construction we take $M=I_6$.
\end{prop}

\begin{proof}
For a rational function we use the degree of the numerator minus
that of the denominator, with $\deg0=-\infty$. For a vector we use
the largest coordinate degree. The spaces
$V_j=\{w\in N:\deg Q(w)\le j\}$ for $j=0,1$ carry evaluation maps
\[
 \begin{aligned}
 E_0:V_0&\longrightarrow F^6,  & (x,y)&\longmapsto x(0),\\
 E_1:V_1&\longrightarrow F^{12}, & (x,y)&\longmapsto (x(0),y(0)).
 \end{aligned}
\]
To prove that both are isomorphisms we use the equality
\begin{equation}\label{eq:degree}
      \deg Q(x,y)=\max(2\deg x,1+2\deg y)-\deg m .
\end{equation}
Anisotropy of $\ph$ prevents cancellation among leading coefficients
in a block, and parity prevents cancellation between the blocks.
In particular $V_j$ is an $F$-vector space.

In \eref{space} the degree bounds allow $6(n+j+1)$ coefficients
before the $6n$ conditions modulo $p$. In \eref{line} the numerator
$w'$ of a column $w'/p$ has $6(2n+j+1)$ coefficients. Membership
in $pN_\ell$ imposes at most $12n$ conditions, since its determinant
ideal is $(p^{12})$. Thus $\dim_F V_j\ge6(j+1)$ in both cases.
For $w\in\ker E_0$ the constant polynomial $Q(w)$ vanishes at zero.
For $w\in\ker E_1$ the polynomial has degree at most one and is
divisible by $t^2$, since the coordinates are regular at zero and
$m(0)\ne0$. Anisotropy forces $w=0$ in either case, as required.

The two ends of the line now give the required multiplier. If
$\deg m=2r+\epsilon$ with $\epsilon\in\{0,1\}$, only one block in
\eref{degree} can contribute the leading term for $0\ne w\in V_0$.
Let $L_0w$ be the coefficient of $t^r$ in the expansion at infinity
of $x$ for $\epsilon=0$, and of $y$ for $\epsilon=1$. Comparing
the constant value of $Q(w)$ at the two ends gives
\[
             Q(w)=\frac{\ph(E_0w)}{m(0)}
                       =(-1)^\epsilon\ph(L_0w).
\]
Thus $L_0$ is an isomorphism and $\iota^\epsilon E_0 L_0^{-1}$ has
multiplier $m(0)$, where $\iota\in\C$ satisfies $\iota^2=-1$.
Composition on the right with a reflection if necessary makes it
proper.

By \eref{degree} both block terms in the pairing for $Q$ between
$V_0$ and $V_1$ have degree at most zero. The pairing is polynomial,
so we can test orthogonality at zero. Since $E_0$ is onto, the
orthogonal complement of $V_0$ in $V_1$ consists of the vectors
with $x(0)=0$. On this complement the linear term gives
$Q(w)=-t\ph(y(0))/m(0)$. A prescribed $M$ now determines the two
sets of columns by the maps
\[
       u\longmapsto E_0^{-1}(Mu),\qquad
       u\longmapsto E_1^{-1}(0,Mu).
\]
They satisfy the form and reduction equations. The sign $\det(g)/m^6$
is $1$ at zero, so comparison of determinant ideals gives
$g\Lambda=N$. Conversely the form equation puts the first six
columns in $V_0$ and the last six in its orthogonal complement in
$V_1$. The prescribed evaluations then determine every column.
\end{proof}

\subsection{Specialization in a parameter}\label{sec:family}
In the families below a line varies at a fixed prime, whereas a
graph and its prime vary together. Over $\kappa(z)$ we assume that
the data are regular at $z=0,1$, the primes remain monic irreducible
of degree $n$ with nonzero constant term, and the subspaces retain
their dimensions.
For graphs we also require the power basis of the residue extension
to remain a basis at both ends. Under these hypotheses the columns
of \eref{basis} specialize with the lattice.

For a varying line, a chart containing both endpoints gives a generator
regular and nonzero there. Locally at either end the correction modulo
$p^2$ uses a unit coefficient of a nonzero linear functional over the
residue extension. The conditions on a numerator $w'$ in the line
case are exactly
\[
       w'\bmod p\in E\bar v,\qquad (w',v)\equiv0\bmod p^2 .
\]
Indeed, after subtracting a multiple of $v$ the numerator is divisible
by $p$, and the second condition places its quotient in the required
hyperplane. For a graph the conditions are simply the equations of
the graph modulo the moving monic polynomial. Polynomial division
in both cases yields linear systems with coefficients regular at the
ends.

The evaluation isomorphisms hold over $\kappa(z)$ and over $\kappa$
at either endpoint. At each end a nonvanishing maximal minor therefore
gives regular columns with the prescribed values. The two minors need
not coincide, since uniqueness makes the solutions agree at the
generic point. For graphs this argument applies also to
$\iota^\epsilon E_0L_0^{-1}$. Its orientation correction is fixed
because a rational function whose square is one is constant.

At infinity the bounds \eref{degree} keep the relevant coefficients
regular. The line denominators are monic, and the normalization for
a graph involves only fixed powers of $t$ and $P$. Thus both reductions
specialize by coefficient extraction, without interchanging limits.

\section{Isometries and isotropic lines}\label{sec:lines}

A pole need not single out an isotropic line. For instance, let $g$
act by the plane matrix in Example~\ref{ex:jump} with $z=t$ on
each of $(x_1,y_1)$ and $(x_2,y_2)$, fixing the remaining coordinates.
At $t=1$ both columns of each plane block of $(1-t)g$ reduce to
$(2,2)$ and all other columns vanish. The image of the reduction is
therefore a totally isotropic plane.

A vector of maximal pole order selects a line in this image.
Interpolation realizes the corresponding neighbor by a global
isometry whose spinor norm records the prime. Over $k$ its
contribution to $\Delta$ will depend only on that prime.

\begin{lemma}\label{lem:neighbor}
At a finite prime $p\ne t$, an isometry taking the standard lattice
to a neighbor has spinor norm of odd $p$-valuation.
\end{lemma}
\begin{proof}
Over the completion a single change of neighbor amounts, up to an
integral isometry, to a dilation on a hyperbolic plane. To see this,
let $v/p$ generate the neighbor $N$ modulo its intersection with the
standard lattice. The vector $v$ is primitive and $p^2\mid q(v)$.
Integrality places the intersection in the hyperplane of \eref{line},
and equality follows from the colengths. By Hensel's lemma the
residue line lifts to a primitive isotropic vector $e$, which belongs
to a hyperbolic pair $e,f$ in the unimodular lattice. Independence
of the lift in \eref{line} shows that the dilation
$e\mapsto p^{-1}e$, $f\mapsto pf$, fixing the complement, gives $N$.
It is $r_{e+pf}r_{e+f}$ and has spinor norm $[p]$.

Integral isometries contribute even valuation. In a diagonal basis
of unit norms, let $x$ be the first vector and $y$ its image. Since
$q(x+y)+q(x-y)=4q(x)$, at least one of $x+y,x-y$ has unit norm.
Reflection in that vector, followed if necessary by reflection in
$y$, takes $x$ to $y$. Induction on the orthogonal complement gives
a product of reflections of unit norm.
\end{proof}

For an isotropic residue line $\ell$ let $h_\ell$ denote the solution
of \eref{basis} with $M=I_6$ and $N=N_\ell$. Over either $F=\kappa$
or $\kappa(z)$,
\begin{equation}\label{eq:lineclass}
                        \sn_q(h_\ell)=[p(t)/p(0)] .
\end{equation}
The odd valuation at $p$ follows from \lref{neighbor}. Integrality
at all other finite primes except $t$ gives even valuation there,
and \eref{spin} gives the trivial unit class at $t$. Factorization in
$F[t]$ thus determines the class, including the constant $1/p(0)$.

\begin{lemma}\label{lem:linepath}
For fixed $p$ over $\kappa$ and two lines $\ell,\ell'$ there is a
rational path from $h_\ell h_{\ell'}^{-1}$ to $1$ in $\SO(q)$ over
$\kappa(t)$ with trivial generic spinor norm. For $\kappa=k$ the
sign $\Delta(h_\ell)$ is independent of $\ell$.
\end{lemma}
\begin{proof}
The smooth projective residue quadric over $E=\kappa[t]/(p)$ has a
point and is therefore rational. Projection from an isotropic point
whose tangent hyperplane avoids $\ell$ and $\ell'$ gives an affine
chart containing both. Such points exist by density, since each
avoidance condition is nonempty and open. Linear interpolation
in this chart gives a path $\ell(z)$ over $E$. Over $\kappa(z)$
the prime $p$ remains irreducible with residue field $E(z)$, so
\sref{family} gives $h_{\ell(z)}$ regular at both ends with the
prescribed values. By \eref{lineclass} the path
$h_{\ell(z)}h_{\ell'}^{-1}$ has trivial generic spinor norm.

For $\kappa=k$ the normalization at zero gives the identity on both
blocks throughout the path of lines. It therefore suffices to compare
the reductions $A(z),D(z)$ of $h_{\ell(z)}$ at infinity. As $p$ is
monic and $-1$ is a square, the unit part of \eref{lineclass} in
\eref{spin} gives
\[
                \sn_\ph(A(z)^{-1}D(z))=[1/p(0)] .
\]
The ratio is regular at the endpoints and its spinor norm is constant,
so \lref{constant} gives equality of signs.
\end{proof}

We can therefore select the line at each step to enlarge the
intersection of two lattices at the given prime.

\begin{prop}\label{prop:iso}
Every $g\in\SO(q)(\kappa(t))$ is a product of the $h_\ell$ followed
by a constant block isometry. If $\sn_q(g)=1$, the number of factors
at each prime is even and the block isometry has trivial spinor norm.
In this case $\Delta(g)=\one$ when $\kappa=k$.
\end{prop}
\begin{proof}
The obstruction to preserving $\Lambda$ at a finite prime $p$
is measured by
\[
  \operatorname{length}_{\kappa[t]_{(p)}}
       \bigl(N'/(\Lambda_p\cap N')\bigr),\qquad N'=g\Lambda_p .
\]
Only finitely many lengths are positive, and at $t=0$ the length is
zero by \eref{blocks}. Where $N'\ne\Lambda_p$ the determinant ideals
agree, so some vector in $N'$ has a pole.

A vector $x\in N'$ of maximal pole order $s\ge1$ gives a primitive
vector $v=p^sx$ in $\Lambda_p$ with $p^2\mid q(v)$ since $q(x)$ is
integral. For the line $\ell=E\bar v$, the neighbor $(N_\ell)_p$ contains
$\Lambda_p\cap N'$ because $(x,w)$ is integral for every $w$ in this
intersection. The additional vector $v/p=p^{s-1}x$ belongs to
$(N_\ell)_p\cap N'$ but lies outside $\Lambda_p$, so the intersection
strictly increases. Since $h_\ell\Lambda_p=(N_\ell)_p$, replacing $g$
by $h_\ell^{-1}g$ decreases the displayed length. At every other
finite prime $h_\ell$ preserves the standard lattice, so the length
is unchanged.

Descent on the sum of the lengths leaves a polynomial isometry.
By \eref{degree} the first six columns are constant in the first
block and zero in the second. Orthogonality and the degree bound
put the last six in the constant second block. Such a block isometry
has even spinor valuation at each $p\ne t$. If $\sn_q(g)=1$,
\eref{lineclass} forces each prime to occur evenly, so the line
factors together have trivial spinor norm and the block isometry
does too. Over $k$ the signs of the line factors cancel prime by
prime by \lref{linepath}, while the block factor has $\Delta=\one$.
\end{proof}

\section{Odd valuations of the multiplier}\label{sec:graph}

A line modification preserves the multiplier. Powers of $P$ account
for its valuation at $t$. At a finite prime $p\ne t$ we can make an
odd valuation even by dividing by a similitude of multiplier $p$.
Its determinant $p^6$ suggests the lattice of colength six in
\eref{space}. When the residue form is hyperbolic we can take the
maximal isotropic subspace to be a graph. The orientation of its
defining map decides whether the resulting similitude lifts to the Levi.

\begin{prop}\label{prop:graph}
Let $p\ne t$ be monic irreducible over $\kappa$, put
$E=\kappa[t]/(p)$ and $\alpha=t\bmod p$. Suppose
$\ph_E\perp-\alpha\ph_E$ is hyperbolic. Let $T$ be a similitude
of $\ph_E$ with multiplier $\alpha$. The matrix $g_T$ of
\pref{interpolate} for the graph $W_T=\{(Ty,y):y\in E^6\}$ lifts
if and only if $T$ has the orientation of $U$.

In this orientation $g_T$ is joined by a generically liftable
rational path to a matrix $A I_{12}+B P$ up to a common proper
diagonal isometry. For $\kappa=k$ it satisfies $\Delta(g_T)=\one$.
\end{prop}

\begin{proof}
\lead{Two possible boundaries}
Witt cancellation gives a similitude $T$ as in the statement, and
composition with $R$ reverses its orientation. The normalization
$M$ in \eref{basis} does not affect the question. By uniqueness a
change of $M$ right multiplies $g_T$ by $\diag(D,D)$ for some
$D\in\SO(\ph)(\kappa)$, preserving the boundary and, over $k$, both
signs. For either orientation,
\begin{equation}\label{eq:options}
                \theta(g_T)\ \in\ \{1,[p(t)/p(0)]\}.
\end{equation}
Away from $p,t$ the matrix is integral and invertible at finite
places. At zero, division by the common diagonal of the reductions
and by the square root of the remaining principal-unit multiplier
leaves an isometry in the kernel of reduction. This is a square by
the proof of \lref{local}. Hence $\theta(g_T)$ is trivial at zero
and \eref{options} follows by factorization.

The graphs of $T$ and $TR$ meet in dimension five, so their
preimages meet in colength one on both sides. Thus $g_T^{-1}g_{TR}$
takes the standard lattice to a neighbor at $p$ and has odd spinor
valuation by \lref{neighbor}. This separates the two orientations
without yet telling us which one lifts.

\lead{Moving the prime}
We seek a graph defined by a scalar multiple of $I_6$ or $R$.
To see why the prime must sometimes move, take
$E=\kappa(\sqrt a)$ and $\alpha=c(1+\sqrt a)^2$.
Then $\alpha$ generates $E$ with minimal polynomial
\[
                 p(t)=t^2-2c(1+a)t+c^2(1-a)^2 .
\]
In $\ph_E\simeq\mathbb H\perp\langle1,c,d,cd\rangle$ the hyperbolic
plane admits every multiplier, and multiplication by $c$ permutes the
last four entries up to squares. Thus $\alpha$ is a similarity factor
and $\ph_E\perp-\alpha\ph_E$ is hyperbolic, yet $[\alpha]=[c]\ne1$
in $E$ by independence of $[a],[c]$ over $\kappa$.
Keeping $p$ fixed would force this nonsquare multiplier on the
graph, whereas a scalar multiple of an isometry has square multiplier.

For general $p$, choose $c_0\in E^\times$ with $E=\kappa(c_0^2)$.
Since $E/\kappa$ is separable, it suffices that $c_0^2$ have
$[E:\kappa]$ distinct conjugates. For $c_0=\alpha+b_0$ two distinct
conjugates $\alpha_i,\alpha_j$ give equal shifted squares only if
$2b_0=-\alpha_i-\alpha_j$. The infinite field $\kappa$ allows us to
avoid these finitely many values and $c_0=0$.

Let $\Sigma$ be $I_6$ or $R$ according to the orientation of $T$.
Rationality of this component of $\GO(\ph)$
(\sref{signs}) gives a rational path $T_z$ over $E$ from $T$ to
$c_0\Sigma$. The associated family of primes is given by
\begin{equation}\label{eq:prime}
       \alpha_z=\lambda(T_z),\qquad
       p_z(t)=N_{E(z)/\kappa(z)}(t-\alpha_z),\qquad n=[E:\kappa].
\end{equation}
The determinant of $1,\alpha_z,\ldots,\alpha_z^{n-1}$ in a fixed
basis of $E$ is nonzero at both ends, hence also generically. Thus
$p_z$ is monic irreducible of degree $n$ with nonzero constant term
generically and at each end. The determinant also ensures that the
coordinates of $T_z$ in the power basis are regular at both ends.
Via $\kappa(z)[t]/(p_z)\simeq E(z)$ the graph therefore satisfies
the hypotheses of \sref{family}.

For the resulting matrix $g_z$, the two possible boundaries in
\eref{options} are $1$ and $[p_z(t)/p_z(0)]$. At $z=0,1$ both are
represented by units, and the second specializes to a nonsquare in
$\kappa(t)$ because the specialized prime occurs with multiplicity
one. As $g_z$ and its inverse are regular there, specialization of
the cover identifies liftability at either end with generic liftability.

\lead{The square endpoint}
Since $J_\Sigma^2=tI_{12}$, we seek $A,B\in\kappa[t]$ with
$A^2-tB^2=p_1=N_{E/\kappa}(t-c_0^2)$ at $z=1$ in \eref{prime}.
Writing $w^2=t$ and letting $\sigma$ run over the $\kappa$-embeddings
of $E$, we separate even and odd powers by setting
\[
      A(t)+wB(t)=\xi\prod_{\sigma}(w+\sigma(c_0)),
           \qquad \xi\in\C,\quad \xi^2=(-1)^n .
\]
Multiplication by the expression at $-w$ gives
$A^2-tB^2=p_1$. Accordingly the matrix
\begin{equation}\label{eq:square}
          g^\circ=A I_{12}+B J_{\Sigma}
                =\begin{pmatrix}A I_6&tB \Sigma\\B \Sigma&A I_6\end{pmatrix}
\end{equation}
has multiplier $p_1$ and determinant $p_1^6$. Evaluating at
$w=-c_0,c_0$ gives $A(c_0^2)=c_0 B(c_0^2)$ with $B(c_0^2)\ne0$,
since the squared conjugates are distinct. Modulo $p_1$ the image
is $W_{c_0\Sigma}$. By containment and determinants the image
lattice is its preimage. At zero the common reduction is $A(0)I_6$,
proper of multiplier $p_1(0)=A(0)^2$. Uniqueness in \eref{basis} therefore
relates $g^\circ$ to $g_{z=1}$ by a common proper diagonal isometry.

By \lref{torus} the boundary of $g^\circ$ is trivial for
$\Sigma=U$ and equals $[p_1]$ otherwise. The specialization argument
transfers this criterion to $g_T$. When $\Sigma=U$, a fixed common
diagonal on the right adjusts the path to start at the prescribed
$g_T$ and changes the endpoint only by such a diagonal.

\lead{The signs}
For $\kappa=k$ and $\Sigma=U$ the common reduction of the graph at
zero has relative sign $\one$. At infinity the degree $n$ of the
moving prime is fixed. A single left multiplier therefore normalizes
the entire family, namely
\[
                      t^{-\lfloor n/2\rfloor}P^{-(n\bmod 2)} .
\]
It lifts, contributes no sign and makes the multiplier a unit at
infinity. The two reductions specialize by \sref{family} and are
invertible at both ends. By \eref{rel} their ratio has trivial spinor
norm over $k(z)$, so \lref{constant} identifies its signs at $z=0,1$.
At the square endpoint $g^\circ=A I_{12}+B P$ belongs to the torus
of \sref{local}, on which both sign maps are trivial. The common
diagonal has no effect, giving $\Delta(g_T)=\one$.
\end{proof}

\begin{cor}\label{cor:factors}
Over $\kappa(t)$ every liftable proper similitude is a product of
matrices from the lifting component of \pref{graph}, powers of $P$,
scalars, common diagonals of proper similitudes of $\ph$ over
$\kappa$, and a proper isometry of trivial spinor norm.
\end{cor}
\begin{proof}
An odd valuation of $m=\lambda(g)$ at a finite prime $p\ne t$
forces the residue form to be hyperbolic. Over the completion
$q\simeq m q$, so the two forms have equal second residues in the
Witt group \cite[Chap.~VI]{Lam}. Unimodularity gives zero for $q$,
whereas $m q$ gives the residue form scaled by the residue of the
unit part of $m$. Scaling is invertible, so the residue form has
zero Witt class.

Consequently \pref{graph} supplies a liftable factor of multiplier
$p$ at each such prime. After division by these factors and a power
of $P$ accounting for the valuation at $t$, the multiplier has even
valuation at every finite prime. Factorization in $\kappa[t]$ writes
it as a square times a constant $b\in\kappa^\times$. Removing the
scalar leaves multiplier $b$, which by reduction at zero is a
multiplier of $\ph$. A reflection if needed makes the corresponding
similitude proper. Division by its common diagonal leaves a liftable
proper isometry and hence one of trivial spinor norm.
\end{proof}

\section{The two-place identity and nonvanishing}\label{sec:lower}

The polynomial in Example~\ref{ex:jump} is a square in $K_0$ and
$K_\infty$ but has four simple zeros. For an isometry of trivial
spinor norm, each finite prime occurs an even number of times among
the line factors. Their contributions to $\Delta$ therefore cancel
in pairs by \lref{linepath}. Each graph factor in the lifting
orientation contributes equally at the two places.

\begin{mainthm}\label{thm:two}
For every $\ell\in L(K)$ one has
\[
                  \delta_0(\rho(\ell))=\delta_\infty(\rho(\ell)).
\]
\end{mainthm}
\begin{proof}
In the factorization of $\rho(\ell)$ given by
Corollary~\ref{cor:factors} for $\kappa=k$, only the graph factors
and the final isometry require comparison between places. They have
$\Delta=\one$ by \pref{graph} and \pref{iso}, respectively.
All remaining factors have trivial sign at each place.
\end{proof}

\lead{Quadratic norm families}
By \pref{iso}, one liftable matrix with trivial signs at both places
suffices for each multiplier in Theorem~\ref{thm:two}. We construct
such matrices by norms and use them again in \sref{curves}.
The stronger \pref{graph} determines which graphs lift at a given
prime and gives a path for each liftable graph.

Let $F/K'$ be any extension over which $q$ remains anisotropic.
Since $q$ has dimension twelve and lies in $I^3$, its multipliers
modulo squares are generated by norms from quadratic extensions
$E=F(\sqrt\beta)$ hyperbolizing $q$ \cite[Theorem~1.1(ii)]{PTW}.
For such an $E$, an isotropic vector $u+\sqrt\beta\,w\ne0$ gives
$u\perp w$ and $q(u)=-\beta q(w)\ne0$. The plane spanned by $w,u$
is a multiple of $\langle1,-\beta\rangle$. Its orthogonal complement
is anisotropic over $F$ and hyperbolic over $E$ by cancellation.
Repeating gives $q_F\simeq\psi\perp(-\beta)\psi$ with $\dim\psi=6$.

In a diagonal basis of $\psi$ take a coordinate reflection $R_\psi$.
For $V\in\{I_6,R_\psi\}$ the families
\[
       xI_{12}+yJ_V,\qquad
       J_V=\begin{pmatrix}0&\beta V\\ V&0\end{pmatrix},
       \qquad J_V^2=\beta I_{12},
\]
have multiplier $m=x^2-\beta y^2$ and determinant $m^6$ on $m\ne0$.
As in \lref{torus}, the pullback of $\rho$ has Kummer class $1$ or
$[m]$ since $m$ is irreducible and both families pass through the
identity at $(1,0)$. At $(0,1)$ their ratio is $\diag(R_\psi,R_\psi)$
of spinor norm $[-\beta]\ne1$, as $-1$ is a square in $F$.
Thus exactly one family lifts. Write $J_\beta$ for its $J_V$ in the
original coordinates.

The map $x+y\sqrt\beta\mapsto xI_{12}+yJ_\beta$ is multiplicative.
Normalize the lift to be $1$ at $(1,0)$. The line from $(1,0)$ to
$(x,y)$ gives an $R$-trivial lift in $L(F)$ for every element of
$E^\times$. By \sref{cover} its image in $\overline H(F)$ has
boundary $[N_{E/F}(x+y\sqrt\beta)]$ under $\partial$.

\begin{proof}[Second proof of Theorem~\ref{thm:two}]
Take $F=K$ and $v\in\{0,\infty\}$. A power of $P$ makes any local
multiplier a unit. Its residue is a multiplier of $\ph$ by
\eref{blocks}, hence a square by \sref{signs}. Hensel's lemma lifts
the square root, so the original class is $1$ or $[t]$. Anisotropy
of $q$ over $K_v$ rules out $\sqrt\beta\in K_v$. Since
$\lambda(J_\beta)=-\beta$, we have $\beta=t b_v^2$ for some $b_v\in K_v^\times$.

Put $X=b_v^{-1}P^{-1}J_\beta$. This is a proper isometry, and
\[
          (PX)^2=b_v^{-2}J_\beta^2=tI_{12}=P^2,
          \qquad P^{-1}XP=X^{-1}.
\]
In the coordinates of \eref{blocks}, $P$ is
$\left(\begin{smallmatrix}0&sU\\ U&0\end{smallmatrix}\right)$
at zero and $t$ times this matrix at infinity. Conjugating $X$
therefore gives, for $r_v(X)=(A,D)$,
\[
       (A^{-1},D^{-1})=r_v(P^{-1}XP)=(UDU,UAU).
\]
Thus $D=UA^{-1}U$ and $A^{-1}D=(A^{-1}U)^2$. Since $\ep$ kills
squares in $\OO(\ph)(k)$ and $\delta_v$ kills scalars and $P$,
we obtain $\delta_v(J_\beta)=\delta_v(X)=\one$.

In $K_v(\sqrt\beta)$, ramified since $\ord_v\beta$ is odd, the
terms of $x+y\sqrt\beta$ have opposite valuation parities when both
are nonzero.
Dividing by the term of smaller valuation leaves a principal unit,
hence a square. Thus scalars, $\sqrt\beta$ and squares generate the
multiplicative group. Their images have trivial $\delta_v$ since the
sign group has exponent two.

Dividing $\rho(\ell)$ by scalars and these norm factors removes its
multiplier without changing either sign. The remaining proper
isometry lifts and hence has trivial spinor norm. By \pref{iso}
we conclude that $\Delta(\rho(\ell))=\one$.
\end{proof}

\begin{cor}\label{cor:nonzero}
For $v=0,\infty$ a point $\ell_v\in L(K_v)$ with
$\delta_v(\rho(\ell_v))=-\one$ does not belong to $G(K_v)^+$.
In particular $u_*$ is nontrivial in the Whitehead groups over
$K_0,K_\infty,K$ and $K'$.
\end{cor}
\begin{proof}
At the other place $w$ the identity has sign $\one$. By local
constancy there are neighborhoods of $\ell_v$ at $v$ and of $1$
at $w$ on which the signs are opposite. Theorem~\ref{thm:two}
excludes any point of $L(K)$ from meeting both neighborhoods.
The projection of the open cell onto $L$ lets us use this separation
to test elementary words in $G$.

Let $U^-,U^+$ be the radicals of the opposite minimal parabolics
over $K$ with Levi $L$. Over any completion of $K$ their points
generate the elementary subgroup \cite[Fact~4.3(2)]{Gi}. At $0$ and
$\infty$ this also follows directly from rank one. By rational
conjugacy and relative Bruhat decomposition \cite[Proposition~5.14
and Theorem~5.15]{BT}, the proper parabolics comprise one fixed
minimal parabolic and the conjugates of its opposite by the radical
of the fixed one.

If $\ell_v$ were elementary, it would be a word in these two radicals.
The exponential map in characteristic zero identifies each radical
with an affine space over $K$, with identity as origin. By weak
approximation in $k(t)$ we can approximate the word coordinates
at $v$ and zero at $w$ simultaneously. The resulting word over $K$
is arbitrarily close to $\ell_v$ at $v$ and to $1$ at $w$. Both
targets belong to $L$, so a sufficiently close word lies in
$U^-LU^+$. The regular projection to $L$ fixes both targets and
would give the forbidden simultaneous approximation.

For $u_*$ in \eref{witness}, the identity $\prod_{i=1}^6d_i=(abcd)^2$
gives norm one. Its vector image $h_*$ is the product of the first
six coordinate reflections. Exchanging the blocks at infinity
preserves the paired signs, so \eref{delta} gives
$\delta_0(h_*)=\delta_\infty(h_*)=-\one$. Nonvanishing over $K$ and
$K'$ follows since elementary products remain elementary after extension.
\end{proof}

\section{Calculation of the quotient}\label{sec:upper}

Over $k'$ the values of $\ph$ represent more than six square classes,
so the sign count over $k$ does not apply directly. The paths used
to compare signs nevertheless reduce the quotient over either field
of constants to a calculation in the first block.

\subsection{Lifts of paths}
\begin{samepage}
Over every extension $F/K'$, Gille's comparison theorem for the
isotropic simply connected group $G$ \cite[Theorem~7.2]{Gi} gives
\begin{equation}\label{eq:comparison}
                        W(G,F)\simeq G(F)/R
\end{equation}
and parabolic reduction identifies the three groups
\[
           G(F)/R\ \longleftarrow\ L(F)/R\
                    \longrightarrow\ \overline H(F)/R .
\]
\end{samepage}
Gille and Stavrova prove these two isomorphisms over connected
semilocal rings when the cocharacter defining the parabolic factors
through a central split subtorus $S$ of the Levi.\footnote{See
\href{https://arxiv.org/abs/2107.01950v4}{\emph{$R$-equivalence on
reductive group schemes}}, arXiv:2107.01950v4, Corollary~3.10.}
Here $S$ is the maximal central split subtorus of $L$, so the
factorization is automatic.

Over a field the open cell and any translate meet in an $F$-point
by Zariski density. Thus the cell generates $G(F)$, and the left
map is surjective since both unipotent radicals are elementary.
For injectivity, a rational path in $G$ between Levi points projects
to one in $L$ wherever it lies in the cell, in particular at both ends.

On the right, $L\to\overline H$ is a torsor under the split torus
$S$. Points and paths lift because the field and the semilocal ring
of the two endpoints have trivial Picard group. Discrepancies at the
ends of a lifted path lie in the rational torus $S$ and are therefore
$R$-trivial.

To calculate the quotient we first restrict to $\kappa=k'$ or $k$
and
\[
           F=\kappa(t),\quad \kappa((t))\quad\text{or}\quad
                      \kappa((t^{-1})).
\]

A rational path in $\GO^+(q)$ with trivial generic boundary lifts
to $L$ over the function field. Finiteness of the cover and normality
of the local rings extend the lift wherever the path is defined,
in particular at both endpoints. The two lifts differ by the spin
scalar $-1$, which belongs to the spin group of any nondegenerate
plane in $q$. This group is a rational one-dimensional torus by the
conic parametrization, so the ambiguity disappears modulo $R$, even
in $H$ for paths of isometries. In particular
\[
                   u_*^2=(-1)^{\binom62}
                           \frac{\prod_{i=1}^6 d_i}{(abcd)^2}=-1
\]
gives order two in view of Corollary~\ref{cor:nonzero} and scalar
extension to $K_0$ or $K_\infty$.

Several factors of Corollary~\ref{cor:factors} can now be removed
without changing a Levi class. Scalars lift through the scalar torus.
For a common diagonal the lift $[j(M/r),r]$ of \sref{cover}, with
$r^2=\lambda(M)$, defines a morphism on $\GO^+(\ph)$ by descent
along the square-root cover. This group is rational by \sref{signs},
so these lifts are $R$-trivial.

On the torus $xI_{12}+yP$ the section of \lref{torus} gives an
$R$-trivial lift of every point by restriction to the line joining
it to $(1,0)$. This accounts for $P$ and, up to a common diagonal,
the endpoint of \pref{graph}. Lifting the path of graphs back from
this endpoint shows that every liftable graph factor is trivial
modulo $R$.

\subsection{Reflection products}
A reflection has determinant $-1$, so it has no spin lift.
To reorder a product of reflections it suffices, however, that
the resulting commutators have $R$-trivial spin lifts. For an
anisotropic quadratic space $V$ over $F$ of dimension at least two,
let $T(V)$ be the image of $R\Spin(V)(F)$ in $\SO(V)(F)$.
If $x,y$ have values in the same square class, then $r_xr_y$ lies
in $T(V)$. For proportional vectors the reflections coincide.
Otherwise their product has trivial spinor norm on the plane they
span and hence lifts to its rational spin group.

In particular, for every $g\in\OO(V)(F)$ the commutator
$g r_x g^{-1}r_x=r_{gx}r_x$ lies in $T(V)$. The subgroup generated
by these commutators is normal in the full orthogonal group, since
conjugation preserves reflections. The quotient is abelian by
Cartan--Dieudonn\'e. Consequently
\begin{equation}\label{eq:comm}
             [\OO(V)(F),\OO(V)(F)]\ \subset\ T(V).
\end{equation}
The abelianization has exponent two because it is generated by
reflections. These statements apply both to $q$ and to either
block, using the inclusion of its spin group in $H$. Thus a
permutation of the factors, or inversion of one of them, alters
the whole product only by an element with an $R$-trivial spin lift.
This permits us to pair line factors at a prime even though each
one separately has odd spinor valuation there.

We first represent a Levi class by a spin point and then reduce
its vector image to a constant isometry in the first block.

\begin{prop}\label{prop:blocks}
The maps induced by the first block and by inclusion,
\[
    \Spin(\ph)(\kappa)/R \longrightarrow H(F)/R
                   \longrightarrow G(F)/R ,
\]
are surjective.
\end{prop}
\begin{proof}
For $F=\kappa(t)$ the paths above remove all factors of
Corollary~\ref{cor:factors} except the liftable isometry. Over a
completion, division by a power of $P$ makes the multiplier a unit.
Its residue is a multiplier of $\ph$ by \eref{blocks}. A common
proper diagonal accounts for that residue, and the remaining
principal unit has a scalar square root. These factors have
$R$-trivial lifts, proving surjectivity of the second map.

For the first map, the vector image of a point of $H(F)$ has
trivial spinor norm. Over $\kappa(t)$ each prime in the factorization
of \pref{iso} occurs evenly. By \eref{comm} and the exponent-two
property we may collect the line factors in pairs and invert the
second member of each pair modulo $T(q)$. Every resulting product
$h_\ell h_{\ell'}^{-1}$ belongs to $T(q)$ by \lref{linepath},
leaving a constant block isometry.

Over a completion the two reductions give a block isometry with
trivial spinor norm by \eref{spin}. Its removal leaves a square of
an isometry by the proof of \lref{local}. Every square belongs to
$T(q)$ by \eref{comm} and the exponent-two property. At infinity
we return the blocks to their original order.

In all cases the remaining matrix $\diag(A,D)$ has proper blocks
and $AD^{-1}$ has trivial spinor norm over $\kappa$ by \lref{local}.
The common diagonal of $D$ lifts by $j$ and is trivial even modulo
spin paths, since $\SO(\ph)$ is rational by the Cayley transform.
Right division leaves $\diag(AD^{-1},I_6)$, which lifts in the first
block. The possible scalar $-1$ is already trivial modulo spin paths.
\end{proof}

\subsection{Counting the constant classes}
For a point of $\Spin(\ph)(k)$ we factor its vector image into
reflections. Each sign records the parity of the number of reflections
in one value class. By \eref{parity} the six counts are all even or
all odd. Pairing reflections of like class modulo $T(\ph)$ leaves
either the identity or one reflection of each class. In the latter
case the plane argument replaces the six reflections by the coordinate
reflections, whose product is $-I_6$. Thus $1,u_*$ represent all
classes over $k$.

Over $k'$ the set of values modulo squares is larger, but
\eref{albert} and \cite[Theorem~7.1]{Gi} identify
$\Spin(\ph)(k')/R$ with $\SK(B_{k'})$. We compute the image of this
group in cohomology to obtain the corresponding bound.

\begin{lemma}\label{lem:residue}
For $B_{k'}=(a,b)_{k'}\otimes(c,d)_{k'}$ the image of Rost's
injection
\[
          \SK(B_{k'})\longrightarrow H^4(k',\Z/2)
\]
is the line spanned by $(a)\cup(b)\cup(c)\cup(d)$.
\end{lemma}
\begin{proof}
Rost's description of the reduced Whitehead group turns the question
into one about ramification. In this proof $H^i(E)=H^i(E,\Z/2)$.
For a biquaternion algebra $D$ over $E$ with Albert quadric $X$,
Rost's theorem \cite[Theorem~2.7]{Gi}, \cite[Theorem~5.3]{Me}
gives the exact sequence
\[
          0\longrightarrow \SK(D)\longrightarrow H^4(E)
                      \longrightarrow H^4(E(X)).
\]

We first show that a class $\gamma$ in this kernel for $D=B_{k'}$
is unramified on the torus with coordinates $a,b,c,d$. At a prime
divisor of the torus the residue field $E$ has transcendence degree
three over $\C$, so $H^4(E)=0$ by the cohomological dimension bound
\cite{Se}. Lifting a transcendence basis and then a separating
primitive element by Hensel's lemma identifies the completion with
$E((u))$ for a uniformizer $u$. All four coordinates are units
and have the square classes of their residues. Thus the completed
algebra comes from the residue biquaternion $D_0$ over $E$.

Rost's sequence gives $\SK(D_0)=1$. To pass to $E((u))$ we use
\cite[Theorems~5.8 and 7.1]{Gi} for the \emph{isotropic} group
$\SL_2(D_0)$, writing $D_0$ as a matrix algebra over its division
representative if necessary. The Whitehead groups on both sides
are the reduced Whitehead groups, since a division algebra stays
division over a Laurent series field by leading coefficients.
Thus $\SK(D_0\otimes_E E((u)))=1$. The embedding
$k'(X)\hookrightarrow E((u))(X_{E((u))})$ places the restriction of
$\gamma$ in the zero kernel over $E((u))$, so its residue vanishes.

Over $E_r=\C(x_1,\ldots,x_r)$ the classes in $H^r(E_r)$ unramified
on the coordinate torus are multiples of $(x_1)\cup\cdots\cup(x_r)$.
This follows by induction from $H^0(\C)=\Z/2$. In the last variable
the only possible nonzero finite residue $\beta$ is at $x_r=0$,
since every other prime has closure meeting the torus. The Faddeev
sequence \cite[Corollary~6.9.3]{GS} and $H^r(E_{r-1})=0$ give the class
$\beta\cup(x_r)$. For $r\ge2$, at the extension of a torus divisor
$v$ of the first $r-1$ coordinates the residue is
$\partial_v\beta\cup(x_r)$ over the residue field with $x_r$
adjoined. Taking its residue at $x_r=0$ gives $\partial_v\beta=0$.
Thus $\beta$ is unramified on the smaller torus, as needed.

For $r=4$ the indicated symbol is nonzero by successive residues.
It vanishes over $k'(X)$ because it is the cup product of the two
quaternion classes. If neither algebra splits there, isotropy of the Albert
form gives pure quaternions in the two algebras with the same
nonzero norm. They generate a common quadratic field, so both
symbols can be written with the same first slot $e$. The repeated
factor $(e)\cup(e)=(e)\cup(-1)$ vanishes.
\end{proof}

One can also obtain the order from Hazrat and Wadsworth
\cite[Corollary~3.6(ii) and Theorem~5.7]{HW}. With independent
degrees in $\Z^4$ for the four quaternion generators, their Laurent
algebra is graded division. Each homogeneous component is spanned
by an invertible monomial. Its centre is
$\C[a^{\pm1},b^{\pm1},c^{\pm1},d^{\pm1}]$, and its central
localization is $B_{k'}$. The grading is totally ramified with
degree-zero field $\C$ and value group quotient $(\Z/2)^4$.
Their formula gives $\mu_4(\C)/\mu_2(\C)$. Under \eref{albert}
the normalized volume $u_*$ of the first block is a primitive
fourth root of unity, since it is central there and squares to $-1$.
For the four-fold Pfister form attached to this central element
see \cite[Example~17.23]{KMRT}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The twist in \sref{cover} gives the group and the asserted indices.
For $\kappa=k',k$ and $F=\kappa(t),\kappa((t))$ or
$\kappa((t^{-1}))$, \pref{blocks} and \eref{comparison} give
\[
 \Spin(\ph)(\kappa)/R\ \twoheadrightarrow\
 H(F)/R\ \twoheadrightarrow\ G(F)/R\ \simeq\ W(G,F).
\]
The leftmost group has at most two elements by the reflection
calculation over $k$ and by \lref{residue} over $k'$. The image of
$u_*$ on the right is nontrivial, since it remains so over $K_0$
or $K_\infty$ by Corollary~\ref{cor:nonzero}. Both surjections are
therefore isomorphisms of groups of order two. Scalar extension
preserves the displayed generator, proving the asserted isomorphisms
and giving order two also over $k'((t))$ and $k'((t^{-1}))$.
\end{proof}

\subsection{Monomial substitutions}

A relation among the five parameter classes forces two disjoint
pairs of diagonal coefficients of $q$ to agree modulo squares.
This raises the split rank. For monomials there is a converse, since
a change of coordinates recovers independent parameters up to squares.

\begin{cor}\label{cor:monomial}
For any extension $F/K'$, dependence of the square classes
of $a,b,c,d,t$ implies $W(G,F)=1$. Suppose $F=\C(x_1,\ldots,x_m)$
and the embedding sends the five parameters to Laurent monomials
times nonzero complex constants. Then $W(G,F)$ is cyclic of order
two generated by the image of $u_*$ if the exponent matrix has
rank five modulo two, and trivial otherwise.
\end{cor}
\begin{proof}
The twelve diagonal coefficients of $q$ have labels in
$\mathcal D\times\F_2\subset\F_2^5$. Each nonzero difference
$(u,\epsilon)$ occurs on at least two disjoint pairs. If $u\ne0$,
the two complementary planes give $u=v+w$ for distinct $v,w\in\mathcal D$.
The pairs $(v,i),(w,i+\epsilon)$ for $i=0,1$ are disjoint and have
the required difference. For $(0,1)$ the two copies of each label
form a pair.

Any dependence therefore gives two orthogonal hyperbolic planes,
since $-1$ is a square. The corresponding split torus of $H$,
together with $S$, gives split rank at least three in $G$. The
table \cite[Theorem~3, type $E_7$]{PS} leaves only the split group
and the indices of ranks three and four. All are rational by
\cite[Theorem~6.1(1),(8)]{Gi}, so \eref{comparison} gives vanishing.

For monomials, coordinate valuations read off the square classes
from the exponents modulo two. If the five rows are independent,
they extend to a basis modulo two. The resulting matrix lifts to
$\GL_m(\Z)$ because elementary additions and swaps lift. Its rows
define monomial coordinates $y_1,\ldots,y_m$ in which the five
parameters are $y_1,\ldots,y_5$ times squares. A diagonal rescaling
removes these squares in $\ph$, and the identical change in the
second block with an extra scalar for $t$ gives the desired isometry
of twelve-dimensional forms.

Conjugation by this isometry identifies the two maps $j$, hence
the Levis in \eref{levi}, and carries $u_*$ to the standard product
up to the spin scalar $-1$. Since $W(G,F)\simeq L(F)/R$, identifying
the Levis suffices. Theorem~\ref{thm:main} over $\C(y_1,\ldots,y_5)$
gives the result, which persists under adjoining the remaining
independent variables by \cite[Theorem~5.8]{Gi}.
\end{proof}

For general embeddings independence alone does not suffice.
In $\C(x,y,c,d,t)$ the substitution $a=x$, $b=(1-x)y^2$ gives
independent classes by the valuations at $x,1-x,c,d,t$. Yet after
removing squares the first three entries of $\ph$ represent zero on
$(1-x,x,\iota)$, where $\iota^2=-1$. The two blocks again give
two hyperbolic planes and $W=1$.

\section{Weak approximation on curves}\label{sec:curves}

Four simple zeros illustrate the obstruction to weak approximation.
Let $k_2=\C((a))((b))$. On the projective line over $k$ consider
the group obtained from Theorem~\ref{thm:main} by substituting
\[
            f=\prod_{j=1}^4(t-\lambda_j),
            \qquad \lambda_1,\ldots,\lambda_4\in k_2
                     \text{ distinct},
\]
for the original parameter. At each zero the local Whitehead group
has order two. Of the sixteen possible tuples of classes only the
two constant ones come from global points, and the closure has
index eight. The pole at infinity has even order and contributes
no obstruction.

More generally, let $X$ be a smooth projective geometrically integral
curve over $k_2$ and $f\in k_2(X)$ nonconstant. The substitution
$t\mapsto f$ extends $G$ to $F=k(X)$, where $k=k_2((c))((d))$,
and replaces $q$ by $q_f=\ph\perp-f\ph$. A closed point $p$ of
$X$ stays closed over $k$ with degree $\deg p=[k_2(p):k_2]$,
since adjoining Laurent variables preserves a finite field extension
and its degree. We may thus regard
\[
       D_f=\{p\in X^{(1)}:\deg p\ \text{and}\ \ord_p f
                                    \ \text{are both odd}\}
\]
as a set of closed points of $X_k$. Its cardinality is even, since
it is congruent modulo two to $\deg\operatorname{div}(f)=0$.

\goodbreak
\begin{mainthm}\label{thm:curve}
Among the completions $F_v$ at the closed points of $X_k$, precisely
those with $v\in D_f$ have nontrivial $W(G,F_v)$. Each of these groups
is cyclic of order two with generator $u_*$. Identifying them by
this generator, one has
\[
 \overline{G(F)}=
 \left\{(g_v)_v\in\prod_{v\in X_k^{(1)}} G(F_v)
         \;\bigm|\; [g_v]_v=[g_w]_w\ \text{for all }v,w\in D_f\right\}
\]
in the product topology, where $[g_v]_v$ denotes the local Whitehead
class. The index is $2^{|D_f|-1}$ if $D_f\ne\varnothing$, and one
otherwise.
\end{mainthm}

On $\mathbb P^1$ the original function $f=t$ gives index two.
For a product of $2r$ distinct monic linear factors over $k_2$,
$r\ge1$, the index is $2^{2r-1}$. The local calculation at one
zero alone cannot explain why a global point has the same class at
all the others. We shall recover each of these classes from a
determinant over $k_2(X)$. This requires comparing reduction at
a point of $X$ with two reductions at the generic point.

\subsection{Interchanging two reductions}

At a point where $f$ has odd order there is a parameter $T$ with
$f=T$ up to a square. The resulting form degenerates along both
$T=0$ and $Y=0$, where $Y$ is $c$ or $d$. A matrix integral at
the generic points of both axes can still have a pole on a third
divisor through their intersection. Such poles obstruct direct
reduction at the closed point.

Let $Z$ denote the other parameter, $D=k_2((Z))$,
$\mathcal A=D[[Y,T]]$ and $q_T=\ph\perp-T\ph$. For either order of
$c,d$ the field $D((Y))$ with its form is a copy of the Laurent
model up to a simultaneous permutation of block coordinates.
We may also replace $a,b$ by successive Laurent parameters over
$\C$ and permute the entries $a,b,ab$ or multiply them by squares
in the resulting coefficient field. A common change of coordinates
in both blocks identifies the forms and merely permutes the paired
signs.

Over each of $D((Y))((T))$ and $D((T))((Y))$ the twelve coefficients
have distinct parities for the full valuation. As in \sref{signs},
the final diagonal residues of an isometry are twelve signs,
multiplicative under composition. Multiplying the signs of matching
coordinates in the two $T$-blocks gives six paired signs. We denote
them by $\sigma_{T,Y}$ when reducing first at $T$ and then at $Y$,
and by $\sigma_{Y,T}$ in the opposite order. In particular
$\sigma_{T,Y}=\delta_0$ for proper isometries with $t=T$.

For $Y=d$ the isometry $g_{61}$ of Example~\ref{ex:jump} has two
diagonal entries equal to
\[
                         \frac{cd+aT}{cd-aT}.
\]
Reducing first at $T$ gives $1$, while reducing first at $d$ gives
$-1$. Thus $\sigma_{T,d}(g_{61})=\one$, whereas $\sigma_{d,T}(g_{61})$
is negative at the labels $a$ and $cd$. The spinor norm $[1-aT/(cd)]$
has odd valuation at the distinguished prime $T-cd/a$, which defines
a third divisor through the intersection.

\begin{lemma}\label{lem:interchange}
For a proper isometry $g$ of $q_T$ over $\operatorname{Frac}\mathcal A$
with trivial spinor norm one has
$\sigma_{T,Y}(g)=\sigma_{Y,T}(g)$.
\end{lemma}
\begin{proof}
\lead{Removal of poles}
At $T$ the matrix $g$ is integral by \eref{blocks}. Grouping the
coefficients by their $Y$-exponents gives $q_T=Q_0\perp YQ_1$.
The two residue forms are anisotropic by parity, so the column
argument of \eref{blocks} gives integrality at $Y$ as well.

Every other height-one prime of $\mathcal A$ has a distinguished
generator $p\in D[[Y]][T]$ by Weierstrass preparation. It is monic,
irreducible over $D((Y))$ and congruent to $T^{\deg p}$ modulo $Y$.
Weierstrass division gives
\[
        \operatorname{Frac}(\mathcal A/(p))=D((Y))[T]/(p).
\]
Thus $\mathcal A_{(p)}$ and $D((Y))[T]_{(p)}$ have both uniformizer
and residue field in common. Any line selected in the length descent
of \pref{iso} determines the neighbor over either ring. We can
therefore remove a pole of $g$ one step at a time with the rational
line matrices of \sref{lines} over $D((Y))(T)$. Each matrix and
its inverse have denominators in $T$ supported at $p$ and are integral
at $Y,T$ by anisotropy. Hence all other height-one lattices are
preserved.

After descent we have $g=h g_0$ with $h$ a product of rational line
matrices and $g_0\in\GL_{12}(\mathcal A)$ by normality. For $g_0$ the
diagonal entries reduce modulo $(Y,T)$ in either order. It suffices
to compare the paired signs of $h$.

\lead{Spinor norm of the correction}
At each distinguished prime $g_0$ has even spinor valuation by the
unit-reflection argument of \lref{neighbor}. As $\sn_{q_T}(g)=1$,
each prime occurs evenly in $h$. Formula~\eref{lineclass} now gives
trivial spinor norm for $h$ already over $D((Y))(T)$. Its reductions
at $T=0$ are the identity, so $\sigma_{T,Y}(h)=\one$. By
\pref{iso} we also have $\delta_\infty(h)=\one$.

\lead{The leading coefficient at infinity}
The distinguished denominators explain why infinity controls reduction
in the opposite order. Let $P_0$ be a product of these polynomials
clearing the denominators of $h$, of total degree $n$. The polynomial
matrix $P_0h$ has $Y$-integral coefficients, since the $Y$-valuation
of a polynomial is the least coefficient valuation. Its degree is at
most $n$ by integrality at infinity.

As $\bar P_0=T^n$, the two diagonal blocks of the $Y$-reduction of
$h$ are isometries of $Q_0,Q_1$ with Laurent polynomial entries in
$T$. They are integral at $T=0$ by the column argument, and their
entries have degree at most zero at infinity. Both blocks are
therefore constant in $T$. Their diagonal entries are the reductions
modulo $Y$ of the coefficients of $T^n$ in the corresponding entries
of $P_0h$. By monicity this is exactly evaluation at infinity followed
by reduction at $Y$. Exchanging the two $T$-blocks leaves the paired
signs unchanged, giving $\sigma_{Y,T}(h)=\delta_\infty(h)=\one$.
\end{proof}

\subsection{Local classes and spin representatives}

At a place with nontrivial quotient we use the identification with
$\{\pm1\}$ given by the next lemma, sending the class of $u_*$ to
$-1$. A constant sign vector then stands for its common entry.

\begin{lemma}[Local Whitehead groups]\label{lem:localclasses}
For a closed point $v$ of $X_k$ the class map on $G(F_v)$ is
continuous with discrete target, and
\[
 W(G,F_v)\simeq
 \begin{cases}
     \Z/2 & v\in D_f,\\
     1 & v\notin D_f.
 \end{cases}
\]
At $p\in D_f$ the class of $u_*$ generates the quotient. In local
coordinates with $f=T h^2$, the class map on the Levi is given by
$\delta_0\circ\rho$ for the model with parameter $T$.
\end{lemma}
\begin{proof}
The residue field at $v$ is finite over $k$. Each of the four
successive complete discrete valuations contributes one dimension
to its square class group by Hensel's lemma, and the final residue
field is $\C$. Thus for $\ord_v f$ even the five classes of
$a,b,c,d,f$ are represented by units in $F_v$ and lie in a space
of dimension four. Corollary~\ref{cor:monomial} gives vanishing.

All zeros and poles come by base change from $X$. At such a point
$p$, with $E=k_2(p)$, the coefficient field of the completion is
$E((c))((d))$. The residue field of $E$ above $b$ is finite over
$\C((a))$, hence of the form $\C((u))$ for a residue uniformizer
$u$. A lift of this field by Hensel's lemma and a uniformizer $w$
above $b$ give $E=\C((u))((w))$. If the ramification index and
residue degree are $e,l$, the parity vectors of $a,b$ in $E$ are
$(l,0),(j,e)$ modulo two for some $j$. Thus their determinant is
the parity of $el=\deg p$. Even degree gives dependence again, while
in odd degree $a,b,ab$ represent the three nonzero classes of $E$.

At $p\in D_f$ we can write $f=T h^2$ with $T$ a local parameter
and $h\in E((T))^\times$. In fact if $f=z^{2m+1}v$ for a parameter
$z$ and a unit $v$, then $T=zv$ and $h=z^m$ work even at a pole.
Scaling the second block by $h$ and changing the first three
coordinates in both blocks as above identifies the Levi over
$E((c))((d))((T))$ with the Levi of Theorem~\ref{thm:main}.
As in Corollary~\ref{cor:monomial}, the lift of the volume is
preserved up to sign. Via $W\simeq L/R$ this gives the group and
generator without requiring an identification of the ambient groups.

In the local model a negative sign excludes elementary points by
Corollary~\ref{cor:nonzero}, and multiplication by $u_*$ exchanges
both signs and classes. This identifies the class map on the Levi.
It is locally constant there, hence also on the open cell by
projection and on $G(F_v)$ by translation.
\end{proof}

For a global Levi point the multiplier need not be a square. Before
applying \lref{interchange} we must remove this obstruction to a
spin representative without changing the global class.

\begin{lemma}[Spin representatives]\label{lem:spinrep}
If $D_f\ne\varnothing$, the natural map $H(F)/R\to G(F)/R$ is
surjective.
\end{lemma}
\begin{proof}
By \sref{upper} it suffices to lift each class of $\overline H(F)/R$
to $H(F)$. For $\bar\ell$ represented by $\ell\in L(F)$ the boundary
is $[\lambda(\rho(\ell))]$ by \sref{cover}. The local model at any
point of $D_f$ shows that $q_f$ is anisotropic over $F$. Thus the
quadratic norm families of \sref{lower}, with $t\mapsto f$, realize
each generator of the multiplier group modulo squares as the boundary
of an $R$-trivial point of $\overline H(F)$. A product of these points
has boundary $\partial(\bar\ell)$. Dividing by it gives a representative
lifting to $H(F)$.
\end{proof}

\subsection{Reduction at the generic point}

At each $p\in D_f$ the six paired signs of a spin representative
agree, so any one pair gives the local class. Only the label $cd$
has odd exponents in both Laurent variables. Reduction
first at $d$ and then at $c$ therefore isolates this pair while the
point of $X$ is still generic.

\begin{lemma}[A common determinant]\label{lem:determinant}
Suppose $D_f\ne\varnothing$ and let $g$ be the vector image of
$s\in H(F)$. The successive generic reductions of $g$ at $d$ and
$c$ yield on the two coordinates labelled $cd$ an isometry
\[
             B_*(g)\in\OO(\langle1,-f\rangle)(k_2(X))
\]
such that $[s]_p=\det B_*(g)$ for every $p\in D_f$.
\end{lemma}
\begin{proof}
In $k_2((c))(X)((d))$, which contains $F$, we have
\[
             q_f=Q_0\perp d Q_1,\qquad
             Q_1=\langle1,c\rangle\otimes\langle1,-f\rangle.
\]
Both $Q_i$ are anisotropic over $k_2((c))(X)$ by completion at
any point of $D_f$ and the distinct value parities there. The
column argument gives diagonal reductions $A_0,A_1$ over
$k_2((c))(X)$. The proof of \eref{spin} works for unequal blocks
with scale $d$, giving
\[
  1=\sn_{Q_0}(A_0)\sn_{Q_1}(A_1)[d]^{(1-\det A_1)/2}.
\]
The $d$-valuation forces $A_1$ to be proper, hence $A_0$ as well.
The unit part shows that the two spinor norms multiply to one over
the residue field. Thus $g'=\diag(A_0,A_1)$ is again a proper
isometry of $q_f$ with trivial spinor norm. In forming blocks we
retain the original coordinate labels.

We compare $g$ and $g'$ at an arbitrary $p\in D_f$. In the coordinates
of \lref{localclasses}, with $E=k_2(p)$ and $f=T h^2$, both matrices
are defined over
\[
                 \operatorname{Frac}(E((c))[[d,T]]) .
\]
This field contains $k$ and the expansion of $k_2(X)$ at $p$.
In a finite sum of functions on $X$ with coefficients in $k$, the
first nonzero coefficient in $d$ remains nonzero after expansion,
by the injection $k_2((c))(X)\hookrightarrow E((c))((T))$.
Passing to quotients gives compatibility with $d$-reduction for
each entry. Since the rescaling by $h$ is independent of $d$, the
expanded matrices have identical diagonal reductions at $d$.
Hence $\sigma_{d,T}(g)=\sigma_{d,T}(g')$, and \lref{interchange}
allows us to put $T$ first on both sides.

Only now can we put $d$ inside $c$. The entries of $g'$ belong to
$k_2((c))(X)$, which embeds in $k_2((d))((c))(X)$. Although the
form still involves $d$, the block relations and the spinor norm
identity for $A_0,A_1$ hold in either order. After reduction at $T$
the diagonal entries of $g'$ are independent of $d$, so their final
residues agree in the two orders. This comparison uses only $g'$,
without identifying the two iterated Laurent series fields.

With $c$ outermost, completion at $p$ again proves anisotropy of
both residue forms. Let $g''$ be the block diagonal isometry given
by the generic $c$-reduction of $g'$. The valuation argument with
scale $c$ gives proper blocks and trivial total spinor norm.
The injection $k_2((d))(X)\hookrightarrow E((d))((T))$ now gives
compatibility with expansion at $p$, so
$\sigma_{c,T}(g')=\sigma_{c,T}(g'')$. This time \lref{interchange}
applies to both matrices over $\operatorname{Frac}(E((d))[[c,T]])$.

The $c$-reduction respects the earlier $d$-blocks. In $g''$ the
part of $A_1$ with $c$-exponent one acts on the two coordinates
labelled $cd$. Its entries lie in $k_2(X)$ since those of $A_1$
lie in $k_2((c))(X)$. Removing the common scale $cd$ gives
$B_*(g)$. In the coordinates with $f=T h^2$ this binary isometry
reduces to a triangular matrix at $T$. The product of its diagonal
residues is therefore its determinant, which already lies in $\{\pm1\}$.

The subscript $cd$ below denotes the paired sign on these coordinates.
By \lref{localclasses} all six paired signs of $g$ give $[s]_p$.
Following just this pair through the two interchanges gives
\[
\begin{aligned}
 {[s]_p}
   &=\sigma_{T,d}(g)_{cd}\\
   &=\sigma_{d,T}(g)_{cd}=\sigma_{d,T}(g')_{cd}=\sigma_{T,d}(g')_{cd}\\
   &=\sigma_{T,c}(g')_{cd}\\
   &=\sigma_{c,T}(g')_{cd}=\sigma_{c,T}(g'')_{cd}=\sigma_{T,c}(g'')_{cd}\\
   &=\det B_*(g).
\end{aligned}
\]
The determinant was taken over $k_2(X)$ and is independent of $p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
Lemma~\ref{lem:localclasses} computes the local quotients and makes
the equality condition closed. When $D_f\ne\varnothing$,
Lemmas~\ref{lem:spinrep} and~\ref{lem:determinant} show that
every global point maps to the diagonal in the product of those
quotients. The points $1,u_*$ realize both elements of the diagonal.

\interlinepenalty=10000
For a tuple satisfying the condition, multiplication by a single
diagonal copy of $u_*^{-1}$ if necessary makes every local class
trivial. At any finite set of places the resulting points are
words in $U^-,U^+$ by \cite[Fact~4.3(2)]{Gi}, even where the
parabolics cease to be minimal. Concatenating the words with
identity parameters at the other places gives one word with a
prescribed list of local parameters at each place. Weak approximation
in the affine coordinates of the radicals gives a word over $F$
as close as desired at all chosen places. This also applies when
$D_f$ is empty. Otherwise the diagonal has order two in a product
of order $2^{|D_f|}$, giving the stated index.
\end{proof}

For the general comparison between weak approximation and localization
of $R$-classes see Sawant \cite[Theorem~5.1 and Corollary~5.2]{Sa}.
Our argument determines the image of localization without computing
its kernel for a general curve. On the projective line the absence
of nontrivial local groups already forces global vanishing. The
additional ingredient is factorization in a quaternion polynomial
ring.

\begin{cor}\label{cor:linecriterion}
For $X=\mathbb P^1_{k_2}$ the following conditions are equivalent.
\begin{gather*}
 D_f\ne\varnothing,\qquad
 (a)\cup(b)\cup(f)\ne0\ \text{in }H^3(k_2(X),\Z/2),\\
 q_f\ \text{anisotropic over }F,\qquad W(G,F)\ne1.
\end{gather*}
If the only points of odd order are two rational points,
$W(G,F)$ has order two.
\end{cor}
\begin{proof}
Successive residues at $b,a$ give $(a)\cup(b)\ne0$ over $k_2$.
At $p\in D_f$ the symbol has residue $\operatorname{res}_{k_2(p)/k_2}((a)\cup(b))$.
This is nonzero since corestriction after restriction
multiplies by the odd degree $\deg p$. The local model in
\lref{localclasses} gives anisotropy and detects the nontrivial
global class of $u_*$ at this completion.

If $D_f$ is empty, the symbol has zero residue everywhere.
At a point of odd order and even degree this follows from dependence
of $a,b$ in the residue square classes and $(-1)=0$. The Faddeev
sequence \cite[Corollary~6.9.3]{GS} and $H^3(k_2,\Z/2)=0$ give
the vanishing of the symbol.

To deduce isotropy directly, let $k_2(X)=k_2(s)$ and consider the
division quaternion algebra $A=(a,b)_{k_2}$. The dependence just
used shows that every monic irreducible $p(s)$ of odd order in $f$
splits $A$ over its residue field. Hence $A[s]/(p)$ is a matrix
algebra and has a nonzero proper right ideal. Euclidean division
in the central variable $s$ gives a monic generator $P$ of its
inverse image in $A[s]$. We obtain $p=PQ$ with both factors monic
of positive degree. Their reduced norms are monic of positive degree
and multiply to $p^2$, so each equals $p$. Constants are reduced
norms too, since $a,b$ generate the square classes and $-1$ is a
square. Factoring $f$ now expresses it as a reduced norm over
$k_2(s)$, since squares are norms of scalars.

Multiplication by an element of norm $f$ identifies the quaternion
norm form with its multiple by $f$. Thus its tensor product with
$\langle1,-f\rangle$ is hyperbolic. It contains the six-dimensional
subform $\langle a,b,ab\rangle\otimes\langle1,-f\rangle$ of $q_f$.
This subspace meets a maximal isotropic four-space in dimension
at least two. The rank argument of Corollary~\ref{cor:monomial}
gives $W(G,F)=1$.

When the only points of odd order are two rational points, there
is a coordinate $s$ with those points as zero and pole. The divisor
of $f/s$ is even, so $\operatorname{Pic}^0(\mathbb P^1)=0$ gives
$f=b_0 s h^2$ with $b_0\in k_2^\times$ and $h\in k_2(s)^\times$.
Scaling the second block by $h$ reduces the assertion to
Theorem~\ref{thm:main} with coordinate $b_0s$.
\end{proof}

All the results above with ground field $\C$ hold with any
algebraically closed field of characteristic zero in its place.
The proofs use algebraic closedness for the final residue field,
roots of constants and the cohomological dimension bound.

\appendix
\section{Comparison with other exceptional indices}\label{sec:other}

\begin{samepage}
The half-spin quotient in \sref{cover} explains why the calculation
for $E_{8,2}^{66}$ does not carry over to our rank-one group.
For comparison, the table gives five vanishing results for simply
connected groups over arbitrary fields. We follow
\cite[Theorem~3]{PS}. Both rank-one indices of $E_6$ are outer.
For a derived kernel of type $D_4$ the anisotropic central torus
adds one dimension in the outer rank-one case, giving superscript
$29$. The inner index with superscript $28$ has rank two. In
particular $E_{6,1}^{28}$ is not an index in these tables.
\par\end{samepage}

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcll@{}}
\toprule
Index & Derived kernel & $W(G,F)$ & Source of vanishing\\
\midrule
$E_{8,2}^{66}$ & $D_6$ & $1$ & \cite[Theorem~1.2]{PTW}\\
$F_{4,1}^{21}$ & $B_3$ & $1$ & \cite{CP}, \cite[Theorem~6.1(6)]{Gi}\\
\({}^1E_{6,2}^{28}\) & $D_4$ & $1$ & \cite{CP}, \cite[Theorem~6.1(6)]{Gi}\\
\({}^2E_{6,1}^{29}\) & \({}^2D_4\) & $1$ & \cite[Proposition~0.1]{Ga}, \cite{Gi}\\
\({}^2E_{6,1}^{35}\) & \({}^2A_5\) & $1$ & \cite[Theorem~B]{PW}, deduction below\\
\bottomrule
\end{tabular*}
\end{center}

The first row is the root generation theorem of Parimala, Tignol
and Weiss. In characteristic zero, Chernousov and Platonov give
rationality for $F_{4,1}^{21}$ and \({}^1E_{6,2}^{28}\), and Garibaldi
gives stable rationality for \({}^2E_{6,1}^{29}\). Each implies
vanishing by \eref{comparison}.

\begin{samepage}
For these three rows and the unitary case below it suffices to
work in characteristic zero. In positive characteristic the group
lifts to a complete discrete valuation ring of characteristic zero
with the given residue field \cite[Corollary~7.3 and Remark~7.4]{Gi}.
The diagram action is unramified, and for each invariant type the
scheme of parabolics is smooth and proper. Hensel's lemma lifts a
point of the special fiber, while the valuative criterion specializes
a point of the generic fiber. The two fibers thus have the same
index, and the cited corollary identifies their Whitehead groups.
\par\end{samepage}

\subsection{The unitary index}
In the last row the vanishing of the quotient for the simply
connected unitary group still leaves a central quotient to consider.
We give the deduction from published results following
\cite[\S5]{PW}.

Let $D/F$ be the quadratic diagram extension in characteristic zero.
By \cite[Theorem~3, type \({}^2E_6\)]{PS} and
\cite[\S27]{KMRT} the derived Levi is $M=\SU(A,\sigma)$ for a
degree-six central simple $D$-algebra with unitary involution.
The simple root at the circled vertex $2$ restricts to the
negative of the middle fundamental weight of $A_5$. Its Tits class
vanishes by \cite[Theorem~2]{PS}. Over $D$ this gives $3[A]=0$,
so the index is one or three. Since the index is square-free,
Chernousov and Merkurjev \cite[Corollary~5.6]{CMU} give $M(F)/R=1$.

The central cocharacter in the simple coroot basis is
$(1,2,2,3,2,1)$, primitive and invariant under the diagram action.
As in \sref{cover}, its coefficient at $2$ gives $M\cap S=\mu_2$
for the maximal split torus $S$. Thus $\overline M=L/S=M/\mu_2$
and the two reductions of \sref{upper} give
$G(F)/R\simeq L(F)/R\simeq\overline M(F)/R$.

\begin{samepage}
For the boundary $\partial$ of a central isogeny onto a semisimple
group $\mathcal G$ with kernel $\mu_2$, Gille's norm principle
\cite[Proposition~II.1.3 and Theorem~II.3.2]{GN} gives
\begin{equation}\label{eq:norm}
       N_{E/F}\partial(R\mathcal G(E))\subset\partial(R\mathcal G(F))
                    \qquad ([E:F]<\infty).
\end{equation}
For an extension $E/F$ let $\partial_E$ be the boundary of
$M\to\overline M$ and let $D_R(E)=\partial_E(R\overline M(E))$.
If $\partial_F(\overline M(F))\subset D_R(F)$, multiplication by
an $R$-trivial point makes any point of $\overline M(F)$ lift to
$M(F)$, where $M(F)/R=1$. The norm principle \eref{norm} gives
$N_{E/F}D_R(E)\subset D_R(F)$ for finite $E/F$. Since restriction
followed by norm is the identity on square classes for odd degree,
it suffices to prove the inclusion over an odd-degree extension
$F_1/F$ splitting $A$ over $DF_1$. Such an $F_1$ is the fixed field
of a Sylow $2$-subgroup in a finite Galois splitting extension
containing $D$. The remaining index divides both three and a power
of two.
\par\end{samepage}

Since $[F_1:F]$ is odd, $DF_1=F_1(\sqrt d)$ is still a field.
Over $F_1$ we have $M=\SU(h)$ for a
hermitian form $h=\langle b_1,\ldots,b_6\rangle$. The quadratic form
\[
                 Q(x)=h(x,x)=
      \langle1,-d\rangle\otimes\langle b_1,\ldots,b_6\rangle
\]
has trivial signed discriminant and Clifford invariant, since its
degree-two invariant is the class $(d,-\prod b_i)$ of the middle
Tits algebra, the discriminant algebra of the involution
\cite[\S\S10, 27]{KMRT}. The group of unitary similitudes with
multiplier $a$ and determinant $a^3$ maps onto $\overline M$ with
scalar kernel $\Gm$. Over a separable closure such a similitude is
$\sqrt a$ times an element of $\SU(h)$. This description gives
boundary $[a]$, and Hilbert 90 gives surjectivity on points. Thus
every boundary is the class of a similarity factor of $Q$.

Modulo squares the similarity factors of $Q$ are generated by norms
from finite extensions $E/F_1$ hyperbolizing $Q$
\cite[Corollary~2.17]{PTW}. We use this result directly when $Q$
is anisotropic. If $Q$ is hyperbolic, we may take $E=F_1$.

\begin{samepage}
If $Q$ is isotropic but not hyperbolic, we can construct the
quadratic extensions directly from $h$. An isotropic vector
splits off a hermitian hyperbolic plane, hence two quadratic
hyperbolic planes. The remaining hermitian coefficients $x,y,z,w$
satisfy $xyzw\in N_{DF_1/F_1}((DF_1)^\times)$, since the plane
has determinant $-1$ modulo norms and the discriminant algebra
is split. Thus $yz/(xw)=xyzw/(xw)^2$ is a norm, and rescaling the
last vector replaces $w$ by $yz/x$. The remaining quadratic form
is $x\pi$ with
\[
     \pi=\langle1,-d\rangle\otimes\langle1,y/x\rangle
                             \otimes\langle1,z/x\rangle .
\]
Since $Q$ is not hyperbolic, the Pfister form $\pi$ is anisotropic.
By cancellation each multiplier of $Q$ is a multiplier of $\pi$
and hence a value of $\pi$. For
$\pi=\langle1\rangle\perp\pi_0$, a nonsquare value has the form
$r^2+u$ with $u=\pi_0(v)\ne0$. The vector $v$ gives a binary
subform $\langle1,u\rangle$ of $\pi$. It is anisotropic, so
$E=F_1(\sqrt{-u})$ is quadratic. Then
$r^2+u=N_{E/F_1}(r+\sqrt{-u})$, and $\pi_E$ is isotropic, hence
hyperbolic. Thus $E$ hyperbolizes $Q$.
\par\end{samepage}

Now let $E/F_1$ be any finite extension hyperbolizing $Q$. If the
quadratic centre remains a field over $E$, then $h_E$ is hyperbolic
too. A common isotropic vector splits off a hermitian
hyperbolic plane and hence two quadratic hyperbolic planes, so the
assertion follows by induction. In a hyperbolic basis
$\diag(sI_3,I_3)$ gives a similitude of multiplier $s$ and determinant
$s^3$. For a split centre the pair $(g,s g^{-{\rm T}})$ in dual bases
with $g=\diag(sI_3,I_3)$ does the same. In either case we obtain a
cocharacter into $\overline M_E$ whose values have boundary $[s]$.
These values are $R$-trivial, so the norm principle places every
generating norm in $D_R(F_1)$. This gives the required inclusion
and proves the last row of the table.

\section*{Finite computations}
\begin{samepage}
The program \texttt{verify.py} checks the $E_7$ root grading, the
pairings of the highest coroot with the simple roots and the values
$(1,-1,-1)$ of $\omega_2,\omega_3,\omega_7$ on $\zeta(-1)$.
The identification with $j(-I_6)$ and the Clifford descent are
proved in \sref{cover}. The program also checks the parities in
\eref{parity} and the coefficient pairs in Corollary~\ref{cor:monomial}. For
Example~\ref{ex:jump} it tests the plane matrices and checks the
four slopes and their combined sign. It also checks Gram identities
for line and graph lattices over $\F_{1009}[t]$ in degrees one
through four, the square endpoint \eref{square} and spinor norms
at selected specializations.

For the primes obtained from \eref{square}, $p(0)$ is a square, so
the quadratic character cannot detect the denominator in \eref{lineclass}.
For $p=t-11$, however, $p(1)=-10$ is a square and $p(1)/p(0)=10/11$
is a nonsquare. A separate test checks the nonsquare spinor norms
at $t=1$ of one line isometry and the ratio of two graph matrices
of opposite orientations. It also checks that the relative spinor
norm of the line at infinity is nonsquare.

These finite-field examples lack the anisotropy of the Laurent
series forms. The proofs of interpolation in arbitrary degree,
specialization in families, the two-place identity, the quotient
calculation and weak approximation are given in the text.
\par\end{samepage}

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}